\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm,top=27mm,bottom=27mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,enumitem}
\usepackage{tikz,fancyhdr,xcolor,titlesec,needspace,xurl}
\definecolor{ink}{HTML}{16314A}
\definecolor{sea}{HTML}{00665F}
\definecolor{shade}{HTML}{E4EDED}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Kazuki Matoya}]{hyperref}
\hypersetup{pdftitle={Improved Deterministic Time Bounds for Linear Matroid Parity over Arbitrary Fields}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\shortTitle}{Deterministic linear matroid parity over arbitrary fields}
\newcommand{\AuthorName}{Kazuki Matoya}

\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2.5pt,parsep=0pt,leftmargin=*}
\newcommand{\code}[1]{\textnormal{\small\texttt{#1}}}
\newenvironment{procedure}[1]{\par\smallskip\noindent\begin{minipage}{\linewidth}\color{ink}\hrule height .8pt\vspace{4pt}%
\textsf{\bfseries #1}\par\vspace{4pt}\hrule height .3pt\vspace{3pt}\normalcolor\small\begin{enumerate}[label=\textsf{\bfseries\arabic*.},leftmargin=2em,itemsep=3pt,topsep=3pt]}{\end{enumerate}\vspace{2pt}\hrule height .5pt\end{minipage}\par\smallskip}

\usepackage{bookmark}
\hypersetup{pdfsubject={Deterministic bounds over arbitrary and fixed finite fields, formalized in Lean 4},
 pdfkeywords={linear matroid parity, blocking phases, shortest augmenting paths, rectangular matrix multiplication, Lean 4}}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}

\renewenvironment{abstract}{\small\begin{list}{}{\setlength{\leftmargin}{1.3em}\setlength{\rightmargin}{1.3em}\setlength{\topsep}{3pt}}\item[]\textbf{Abstract.}\enspace}{\end{list}}
\title{Improved Deterministic Time Bounds for Linear Matroid Parity over Arbitrary Fields}
\author{Kazuki Matoya}
\date{}
\newcommand{\repo}{https://github.com/tomabou/linear_matroid_parity_nr32}
\newcommand{\filelink}[2]{\href{\repo/blob/HEAD/#1}{\code{#2}}}
\newcommand{\module}[1]{\filelink{UMP/#1.lean}{#1}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
{\fontsize{18.5}{22.5}\selectfont\bfseries\color{ink}Improved Deterministic Time Bounds for\\[3pt]Linear Matroid Parity over Arbitrary Fields\par}
\vspace{9pt}
{\large\AuthorName\par}
\end{center}

\begin{abstract}
Given a full-row-rank $r\times M$ matrix with $M=2n$ columns
partitioned into pairs, linear matroid parity asks for a maximum
number of pairs whose columns are jointly independent.
Over any field $F$ with exact unit-cost arithmetic and equality tests,
we give a deterministic algorithm using
$O_{F,\varepsilon}(Mr^{3/2+\varepsilon}+M\sqrt r\log_2 n)$
operations for every $\varepsilon>0$ and $r\ge1$.
For $\varepsilon<1/2$ this improves on the deterministic $O(Mr^2)$
bound of Hamada and Iwata whenever $\log n=o(r^{3/2})$.
Over a fixed finite field, grouping identical ordered pairs gives
$O_{F,\varepsilon}(Mr^{3/2+\varepsilon})$ for every input width.
The main step turns one shortest augmenting path search into a
phase that exhausts the current shortest length. Disjoint exchanges
can cancel in a joint determinant. We retain the matrix at the first
contact between trees and test the cumulative exchange. A tightness
identity reduces each blossom boundary to a space of signed minors,
so local decisions can be revised within the same phase.
For each program a \href{\repo/blob/HEAD/UMP/UnitDeterministic.lean}{Lean~4 proof}
establishes optimality and the cost bound for the same evaluation.
\end{abstract}

\section{Introduction}\label{sec:intro}

Graph matching and linear matroid intersection admit a common
description. Represent an edge $uv$ by the pair $(e_u,e_v)$ of
coordinate vectors. A set of edges is a matching exactly when all
its vectors are independent. For two matroids represented over the
same field by columns $a_j,b_j$, the pairs $((a_j,0),(0,b_j))$
in the direct sum encode common independence. In \emph{linear matroid
parity} the pairs are arbitrary. We study the unweighted problem,
in which every selected pair contributes one to the objective.

\paragraph{Background.}
Lawler introduced matroid parity~\cite{Lawler}. For general matroids
given by an independence oracle the problem can require exponentially
many queries~\cite{Lovasz,JK}. Lov\'asz showed that a linear
representation permits a deterministic polynomial algorithm and
developed applications of matroid matching~\cite{Lovasz,Applications}.
Gabow and Stallmann~\cite{GS} gave an augmenting path algorithm.
Iwata and Kobayashi~\cite{IK} obtained a polynomial algorithm for
the weighted problem. A separate formalization treats weighted
parity \emph{bases} with bounded integer weights in a word RAM
model~\cite{WordParity}. Even rank does not guarantee a parity basis.

\paragraph{Comparison of time bounds.}
Let $M=2n$ be the number of columns, $r$ the rank and
$L=\lfloor\log_2 n\rfloor$. Table~\ref{tab:bounds} separates
the cost of handling the width of the input from the main term.
Ordering and merging labels during the searches contribute the term
$O(M\sqrt r\,L)$. The linear algebra uses only operations in the
input field.

\begin{table}[!htb]
\centering\small
\setlength{\tabcolsep}{2pt}
\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Algorithm & Type & Field & Time bound\\
\midrule
Gabow and Stallmann~\cite{GS} & Deterministic & Arbitrary & $O(Mr^\omega)$\\
Hamada and Iwata~\cite{HI} & Deterministic & Arbitrary & $O(Mr^2)$\\
\textbf{This work} (Thm.~\ref{thm:main}) & Deterministic & Arbitrary &
{\boldmath$O_{F,\varepsilon}(M(r^{3/2+\varepsilon}+\sqrt r\,L))$}\\
\textbf{This work} (Thm.~\ref{thm:finite}) & Deterministic & Fixed finite $F$ &
{\boldmath$O_{F,\varepsilon}(Mr^{3/2+\varepsilon})$}\\
\midrule
Cheung, Lau and Leung~\cite{CLL} & Randomized & Large sampling field & $O(Mr^{\omega-1})$\\
\bottomrule
\end{tabular*}
\caption{Unweighted linear matroid parity under unit-cost field
operations. Here $L=\lfloor\log_2 n\rfloor$, $\omega$ is a feasible exponent for square matrix
multiplication and $\varepsilon>0$ is arbitrary.}\label{tab:bounds}
\end{table}

The deterministic bounds in the arbitrary-field rows treat
operations and equality tests in the given field as exact.
The randomized algorithm uses a skew-symmetric matrix
formulation~\cite{GI,CLL}. Its error bound requires random
substitutions from a sufficiently large set of field elements,
possibly in an extension field. Both of our algorithms work
directly over the input field, including $\mathbb F_2$.

\paragraph{From a shortest path to a blocking phase.}
Given the fundamental matrix, Hamada and Iwata's search finds a
shortest augmentation in $O(Mr)$ time~\cite[Theorem 1.1 and Lemma 4.59]{HI}.
Measure its length $\ell$ by the
number of pairs whose membership changes. If $u$ pairs are still
missing from an optimum, then $u(\ell+1)\le r$. Thus once $\ell$
reaches $\sqrt r$, at most $\sqrt r$ further augmentations are needed.
The difficulty lies in the shorter lengths.

In bipartite matching, Hopcroft and Karp~\cite{HK} exhaust one
shortest length per phase. The distance estimate suggests the same strategy here. Sharing a search
is difficult even for graphic matroid parity~\mbox{\cite[Section 1.1]{Terao}}.
We work with a dense
matrix representation. Our goal is a phase whose cost grows
sublinearly in the number of augmentations that it accounts for.

\paragraph{Why disjointness does not suffice.}
Over $\mathbb F_2$ take coordinate vectors $e_0,\ldots,e_3$ and the pairs
\[
 (e_0+e_2,e_1),\qquad (e_0+e_1+e_2,e_3),\qquad (e_0,e_2).
\]
Starting with the coordinate basis, either of the first two pairs
can enter by replacing two basis positions. Their individual exchange
matrices on rows $0,1$ and $2,3$, respectively, are identities.
Both the row sets and the pair labels are disjoint. Yet the first
column of the second pair is the sum of the two columns of the first.
Their joint exchange matrix is singular. In fact, choosing the first
pair blocks all insertions, although the last two pairs form a basis.
Thus a certificate of simultaneous feasibility has to control the
entire change of basis. This example also distinguishes blocking
a length from finding the longest possible sequence at that length.

\subsection{Main results and scope}
Write $[n]=\{0,\ldots,n-1\}$. The label $(j,b)$ denotes member
$b\in\{0,1\}$ of pair $j$, even when two columns coincide. Throughout,
$A\in F^{r\times([n]\times\{0,1\})}$ is \emph{admissible} if
$r>0$ and $\operatorname{rank}A=r$. Thus $r\le 2n$ and $n\ge1$.
A solution is a Boolean array of length $n$ whose marked pairs have
jointly independent columns and maximum cardinality. All costs below
use the arithmetic and comparison model of Section~\ref{sec:model}.

\begin{theorem}[Arbitrary fields]\label{thm:main}
Fix a field $F$ with decidable equality and $\varepsilon>0$.
There are a deterministic program $p$ and a constant $K>0$,
depending only on $F$ and $\varepsilon$, such that on every
admissible input $A$, evaluation of $p$ returns a solution at cost
\begin{equation}\label{eq:any}
        c\le K M\bigl(r^{3/2+\varepsilon}+\sqrt r\,\lfloor\log_2 n\rfloor\bigr).
\end{equation}
The same evaluation also satisfies
$c\le K(1+\lfloor(\log_2 n)/r\rfloor) M r^{3/2+\varepsilon}$.
In particular, for every integer $b\ge0$ the same $p$ and $K$
give $c\le K(b+1)M r^{3/2+\varepsilon}$ whenever $n\le 2^{br}$.
\end{theorem}

\begin{theorem}[Fixed finite fields]\label{thm:finite}
Fix a finite field $F$ with decidable equality and $\varepsilon>0$.
There are a deterministic program $p_F$ and a constant $K_F>0$,
depending only on $F$ and $\varepsilon$, such that on every
admissible input $A$, evaluation of $p_F$ returns a solution at cost
\begin{equation}\label{eq:finite}
        c\le K_F\, M r^{3/2+\varepsilon}.
\end{equation}
\end{theorem}

In both statements the field is fixed before the input. The first
program needs only field operations and equality tests on scalars.
The second also uses an enumeration of $F$. It retains one
representative of each ordered pair of columns, runs the first
program on these representatives and lifts the answer.
Over a field of size $s$, at most $s^{2r}$ pairs remain. This is
exactly the kind of width bound needed in Theorem~\ref{thm:main}.
The cost of grouping and lifting is linear in $Mr$ for fixed $s$.
We make no uniformity claim as $s$ grows.

\paragraph{When does the bound improve?}
Fix $0<\varepsilon<1/2$. Dividing \eqref{eq:any} by $Mr^2$
gives at most $K(r^{-1/2+\varepsilon}+L/r^{3/2})$. Thus the new
bound is $o(Mr^2)$ whenever $\log n=o(r^{3/2})$ as $r\to\infty$.
If $\log_2 n\le a r^{1+\varepsilon}$ for a constant $a>0$,
then already $c\le K(1+a)Mr^{3/2+\varepsilon}$.
Theorem~\ref{thm:finite} gives the same order without a width
restriction. For very wide inputs over infinite fields the
$O(Mr^2)$ bound can be smaller.
If the optimum has $\nu$ pairs,
Hamada and Iwata~\cite[Remark 1.2]{HI} also give an output-sensitive
bound of $O(Mr(1+\nu))$ including the input scan. This bound is
smaller when $\nu=o(r^{1/2+\varepsilon})$.

Theorem~\ref{thm:main} applies to $\mathbb Q$ and $\mathbb R$.
Over $\mathbb R$ the model assumes, in particular, that testing
whether a pivot is exactly zero costs one operation. The result
gives neither a bit bound for rational arithmetic nor a stability
guarantee for floating-point computations. The asymptotic choice
of a multiplication scheme gives no practical crossover size.

\subsection{How the algorithm shares one search}
Fix an independent selection $J$ admitting no gain shorter than
$\ell=2k+1$. A gain increases the number of pairs by one.
Maximizing $k|U|+|J\cap U|$ over independent selections exposes
a face of their convex hull containing $J$. A selection $U$ on
this face with $t$ extra pairs differs from $J$ in exactly
$t\ell$ positions. We call it a tight endpoint. Three steps turn
this observation into an algorithm.

\begin{enumerate}
\item \emph{Test the endpoint.}
At the first contact between trees in a synchronized search, keep
the matrix and the laminar family of blossom cuts. Equality in a
sum of nonnegative slacks forces every contributing matching term
of a tight exchange to cross each positive cut once. This holds
for the entire support, before any cancellation of terms.
\item \emph{Allow local replacement.}
One crossing makes the exterior test linear in a vector of signed
minors for each cut. Tabulate a basis of realizable vectors at
each size. The algorithm appends records to an auxiliary minor.
Only the last record of a growing block determines its input pairs,
so a later success can revise an earlier choice. A sequence of
shortest gains leading to the final endpoint exists even when
successive decoded selections do not form such a sequence.
\item \emph{Pay for the sweep.}
At the outermost level each extension is decided by a sequence
of linked $2\times2$ minors. A failed comparison certifies a
dependence that persists under later pivots. Scan the central
pairs once and apply accumulated numerical updates by rectangular
multiplication. The number of successes controls the cost of a
phase, and the deficit bound controls their sum.
\end{enumerate}

\noindent
Write $m$ for the number of pairs passed to the common algorithm
and $N=2m$. Thus $m=n$ in Theorem~\ref{thm:main}, whereas
$m\le |F|^{2r}$ in Theorem~\ref{thm:finite}. Set
$\delta=\varepsilon/2$ and $H=1+\lfloor(\log_2 m)/r\rfloor$.
The critical estimate below is the cost of a short phase with
$t$ gains. A single phase can have many more than $\sqrt r$ gains.
Only the search pays for $H$ and it runs once per phase.
For the numerical updates we use the all-fields bound
$\omega_F(1,\tfrac12,1)=2$~\cite{AVZ,OAI}. Tiling keeps the
exponent slack on $r$ even when $N$ is much larger.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Operation & Cost bound & Reference\\
\midrule
Group and lift (finite fields) & $O_F(Mr)$ & \S\ref{sec:model}\\
Lengths 1 and 3 together & $O_{F,\delta}(Nr^{3/2+\delta})$ & Prop.~\ref{prop:prefix}\\
Short phase, $5\le\ell<\sqrt r$ & $O_{F,\delta}(Nr(H+r^\delta\sqrt{1+t}))$ & Prop.~\ref{prop:phasecost}\\
One long search & $O(NrH)$ & Prop.~\ref{prop:phasecost}\\
Restore $a$ exchanged rows & $O_{F,\delta}((1+a/\sqrt r)Nr^{1+\delta})$ & Lemma~\ref{lem:restore}\\
\bottomrule
\end{tabular*}
\end{center}
Restoration is charged separately for each short hit and each
long gain. Section~\ref{sec:schedule} gives the algorithm,
Section~\ref{sec:total} sums the costs and Section~\ref{sec:lean}
identifies the corresponding formal statements.

\section{Exchange distance and tight endpoints}\label{sec:metric}

For a set $J$ of pair indices let $V(J)$ denote the set of both column
labels of every pair in $J$, and let $\langle J\rangle$ be the span of
the corresponding columns. Thus $J$ is independent if
$\dim\langle J\rangle=2|J|$. Write $\nu$ for the maximum size of an
independent set of pairs. For independent $J,U$, put
\[
 d(J,U)=|J\triangle U|=|J|+|U|-2|J\cap U|.
\]
A \emph{gain} from $J$ to $U$ is a change with $|U|=|J|+1$.
Its support is $J\triangle U$ and its length is $d(J,U)$.
We count pairs throughout. Removing $a$ pairs requires adding $a+1$,
so every gain has odd length. For $k\ge0$
and $\ell=2k+1$, write $\mathrm{Ready}_k(J)$ if $J$ is independent
and admits no gain shorter than $\ell$. A phase starts with this
condition and aims to establish $\mathrm{Ready}_{k+1}$. The results
of this section hold over any field.

\subsection{Comparing with an arbitrary larger selection}

\begin{lemma}[Distance comparison]\label{lem:compare}
If $\mathrm{Ready}_k(J)$ and $U$ is independent with $|U|=|J|+t$,
$t>0$, then there are $t$ gains from $J$ with pairwise disjoint
supports contained in $J\triangle U$. Consequently
\begin{equation}\label{eq:compare}
                 t\ell\le d(J,U),\qquad t(\ell+1)\le 2|U|\le r.
\end{equation}
If $t\ell=d(J,U)$, each of these gains has length $\ell$ and their
supports partition $J\triangle U$.
\end{lemma}

\begin{proof}
Contract the common pairs $J\cap U$ by passing to the quotient by
their span. Write $X=J\setminus U$ and $Y=U\setminus J$. In this
quotient both sets are independent. Let $P,Q$ be their spans,
respectively. We need a projection onto $Q$ whose restriction to $P$
is injective. This exists even over the two-element field. Indeed,
choose a maximal subspace $W$ with $P\cap W=Q\cap W=\{0\}$. If $Q+W$
is proper then so is $P+W$, by $\dim P\le\dim Q$. Two proper subspaces
cannot cover a vector space. In the incomparable case the sum of a
vector in each but outside the other lies in neither. A vector outside
both sums would enlarge $W$ by one dimension while preserving both
zero intersections, a contradiction. Hence projection along $W$
fixes the columns of $Y$ and preserves independence of $X$.
Any family of projected columns that is independent lifts to an
independent family in the quotient. Restoring the common pairs
then gives independence in the original space.

Extend the projected columns of $X$ by $2t$ individual vectors to a
basis of $Q$. In that basis the columns of $Y$ form a nonsingular
square matrix $M$. Its rows come in pairs except for the $2t$
individual rows, and all columns come in pairs. We apply the
partition argument of Hamada and Iwata~\cite[Section~3.4]{HI} to
the determinant of this matrix.

Represent each determinant term by a perfect matching of rows to
columns. Add the fixed edges joining mates on both sides. Only the
$2t$ individual rows have degree one. All other vertices have degree
two, so the components consist of cycles and exactly $t$ paths.
A single matching need not certify that the minor of a path is
nonsingular, because different terms may cancel.

Let $c(\pi)$ be the sum, with signs, of the terms having component
partition $\pi$. Since $\sum_\pi c(\pi)=\det M\ne0$, choose $\pi$
with $c(\pi)\ne0$ and $c(\pi')=0$ for every strict refinement $\pi'$.
Write $R_B,C_B$ for the rows and columns in a block $B\in\pi$.
They are equinumerous by the matching. Set the entries of $M$ between
different blocks to zero to obtain $M_\pi$. All mate edges already
lie within blocks. A matching uses only within-block entries exactly
when its component partition refines $\pi$. Consequently
\[
  \pm\prod_{B\in\pi}\det M[R_B,C_B]
    = \det M_\pi
    = \sum_{\pi'\text{ refining }\pi} c(\pi')
    = c(\pi)\ne0 .
\]
The sum includes $\pi$ itself. Thus every path block gives a
nonsingular minor of $M$, including in characteristic two.

A path block involving $a$ old pairs has $2a+2$ rows and hence $a+1$
incoming pairs. Replace the basis vectors indexed by its rows with
the columns of those incoming pairs. Expansion along the unchanged
basis vectors gives, up to sign, the corresponding nonzero minor.
Dropping the remaining individual vectors and lifting yields a gain
from $J$.
The $t$ paths use disjoint labels, so the sum of their lengths is at
most $d(J,U)$ and at least $t\ell$. Equality gives the partition
assertion. Finally $d(J,U)+t=2|U\setminus J|\le2|U|$.
\end{proof}

In particular an independent selection is optimal exactly when it
has no gain.
If $|J|<\nu$ and $\ell$ is the shortest length, its deficit satisfies
\begin{equation}\label{eq:deficit}
                  (\nu-|J|)(\ell+1)\le r .
\end{equation}
All gains supplied by the lemma start at the same $J$. To pass from
this simultaneous statement to a sequence we need the equality case.

\subsection{Changing the reference selection}

For fixed $k$ assign weight $k+1$ to pairs in $J$ and $k$ to all others.
The weight of $U$ and its loss relative to $J$ are
\begin{align*}
 w_J(U)&=k|U|+|J\cap U|,\\
 L_J(U)&=(k+1)|J|-w_J(U)
   =\tfrac12\bigl(d(J,U)-\ell(|U|-|J|)\bigr).
\end{align*}
When $\mathrm{Ready}_k(J)$ holds, $L_J(U)\ge0$ for every independent
$U$, by Lemma~\ref{lem:compare} for larger sets and directly otherwise.
Call $U$ a \emph{tight endpoint} from $J$ if it is independent and
$L_J(U)=0$. Necessarily $|U|\ge|J|$.

\begin{lemma}[Residual endpoints]\label{lem:residual}
Suppose $\mathrm{Ready}_k(J)$ and $T$ is tight from $J$. Then
$\mathrm{Ready}_k(T)$, and for every independent $U$,
\begin{equation}\label{eq:loss}
 L_T(U)=L_J(U)+|(J\triangle T)\cap(T\triangle U)|.
\end{equation}
Thus $U$ is tight from $T$ exactly when it is tight from $J$ and
$J\triangle T\subseteq J\triangle U$. Every gain from $T$ to $U$ has length
at least $\ell+2|(J\triangle T)\cap(T\triangle U)|$. Moreover, the tight endpoints of size $|J|+t$ from $J$ are
precisely those reachable by $t$ consecutive gains of length $\ell$.
\end{lemma}

\begin{proof}
The distance identity
\[
 d(J,U)=d(J,T)+d(T,U)-2|(J\triangle T)\cap(T\triangle U)|
\]
and $L_J(T)=0$ give \eqref{eq:loss}. Both terms on its right are
nonnegative. For a gain to $U$ the left side equals
$(d(T,U)-\ell)/2$, proving the stated lower bound and readiness.
The intersection term vanishes precisely when every label changed
between $J$ and $T$ is still changed at $U$. This gives the
characterization of tightness from $T$ and, by iteration, shows that
a chain of length-$\ell$ gains ends at a tight set.

Conversely, let $U$ be tight from $J$ with $t>0$. Choose one gain
$J\to J'$ from the equality case of Lemma~\ref{lem:compare}. It has
length $\ell$, hence $J'$ is tight from $J$, and
$J\triangle J'\subseteq J\triangle U$. The first part of this lemma
now makes $U$ tight from $J'$. Induct on $t$, using $d(J,U)=0$
in the base case. At every step the gain is shortest by readiness.
\end{proof}

This distinction between a chain and its endpoint allows the algorithm
to revise earlier choices. For instance, if $T,U$ are both tight
from $J$ and $|U|=|T|+1$, then
\[
 d(T,U)=\ell+2\,|(J\triangle T)\setminus(J\triangle U)|.
\]
Thus a revision may move farther than $\ell$. A
length-$\ell$ gain from $T$ must avoid \emph{all} of $J\triangle T$.
If no tight endpoint from $J$ larger than $T$ has support
containing $J\triangle T$, then
$\mathrm{Ready}_{k+1}(T)$. Conversely, any such endpoint gives a
length-$\ell$ first step from $T$. For the cost analysis one can
choose a witnessing chain after the last revision of a phase.

\subsection{Realizing an endpoint by one basis exchange}

Complete $V(J)$ to a basis by a set $S$ of columns of the identity
matrix $I_r$. Call these columns \emph{singletons}, with labels
distinct from the input labels. Such a completion exists since the
identity columns span the ambient space. In particular,
$2|J|+|S|=r$. We distinguish the labels of the singletons from
their positions in a packed array.

\begin{lemma}[Completion with surviving singletons]\label{lem:tightspan}
If $\mathrm{Ready}_k(J)$ and $U$ is tight from $J$, then
$\langle J\rangle\subseteq\langle U\rangle$. Consequently $V(U)$
can be completed using a subset of $S$. The same assertion holds
relative to any current completion of a tight $T$ for an endpoint
tight from $T$.
\end{lemma}
\begin{proof}
By tightness, $U$ maximizes $w_J$ over independent selections.
Suppose a column $v$ of a pair $j\in J\setminus U$ lies outside
$\langle U\rangle$. Adjoining $v$ preserves independence. If its mate
can also be adjoined, adding $j$ increases $w_J$ by $k+1$,
contradicting maximality. Otherwise express the mate in the independent
family $V(U)$ together with $v$. Some column of a pair in $U\setminus J$
has a nonzero coefficient, since the columns of $J$ are independent.
Replace this column by the mate, a valid exchange since its
coefficient is nonzero, and discard the other column of the displaced
pair. The resulting independent selection has size $|U|$ and overlap
with $J$ larger by one, again impossible. This proves the
inclusion. Now $V(U)$ and $S$ span the whole space, so one may extend
$V(U)$ within their union. Apply the same proof at $T$ using
Lemma~\ref{lem:residual}.
\end{proof}

Let $B$ be the ordered basis matrix on $V(J)\sqcup S$. Write
$D=B^{-1}A$ and let $C$ be its restriction to the nonbasic columns.
With basic labels first define the alternating matrix
\[
           K_{\rm in}=\begin{pmatrix}0&C\\-C^{\mathsf T}&0\end{pmatrix}.
\]
For a proposed pair selection $U$ and $S'\subseteq S$, write
$P=J\triangle U$, $\Sigma=S\setminus S'$,
$R=V(J\setminus U)\sqcup\Sigma$ and $L=V(U\setminus J)$.
If $|R|=|L|=a$, then in row-first order
\begin{equation}\label{eq:basicpf}
 \operatorname{Pf} K_{\rm in}[V(P)\sqcup\Sigma]
                =(-1)^{a(a-1)/2}\det C[R,L].
\end{equation}
Indeed the matching expansion pairs rows with columns, giving the
determinant signs and the common sign for interleaving the two sides.
With unequal sides the restriction is singular and the proposed
basis has the wrong size. With equal sides, expand the proposed
basis determinant in $B$ coordinates along its unchanged columns.
The remaining determinant is $\pm\det C[R,L]$. Thus $V(U)\sqcup S'$
is a basis exactly when the restriction is nonsingular. The empty
minor has determinant one. The Pfaffian identity $\det K=(\operatorname{Pf}K)^2$
for even alternating matrices is polynomial over the integers and
holds also in characteristic two.

Call a gain together with a choice of such a completion an
\emph{augmentation}. For a tight endpoint $U$ with $t=|U|-|J|$,
choose a completion as in Lemma~\ref{lem:tightspan}. Then
\[
 |P|=t\ell,\qquad |\Sigma|=2t,\qquad
 a=2|U\setminus J|=|P|+t=t(\ell+1).
\]
In particular every shortest gain admits a completion, by taking
$\ell$ equal to its length. If $T$ is already tight from $J$ with
a chosen completion $S_T\subseteq S$, every length-$\ell$ gain
from $T$ can use a completion obtained by deleting two members of
$S_T$. Lemmas~\ref{lem:residual} and~\ref{lem:tightspan} therefore
give a nested extension of the cumulative support in both the input
and the singleton labels. One can test the entire phase on the
dictionary at its start and apply the final exchange only once.

\section{The program and its accounting}\label{sec:model}

\subsection{Arithmetic, comparisons and array access}

\paragraph{Evaluation.}
The unit of analysis is one evaluation of a finite, typed program.
For an input matrix $A$ and an argument $x$, let
$\mathsf{run}_A(p,x)=(y,c)$ denote its result and its
charge $c\in\mathbb N$. In a composition, if the two evaluations
give $(y,c_1)$ on $x$ and $(z,c_2)$ on $y$, the result is
$(z,c_1+c_2+1)$. A branch pays for the test, the selected arm and
one unit of control. Thus the charge follows the choices made on
the particular input.

In the scalar language \code{Code}, field arithmetic, zero tests,
index comparisons, successor, truncated subtraction, integer quotient
and remainder each cost one. Addition and multiplication capped at a
supplied index each cost two. A guarded array read with a default
costs two, and a guarded input entry costs three. These charges are
in addition to computing the arguments. Arrays and list tails can be
passed by reference. For instance, once the length $h$ is known,
tabulating a vector with cell costs $c_i$ costs
$2+\sum_{i\in[h]}(c_i+3)$, including the writes.
A bounded fold pays for its bound, initial value and visited bodies,
plus one unit at entry, two per iteration and one final test.
A stopping loop pays three per continuing step and two on early
exit, or one for the exhausted guard. The scalar language charges for
copying or initializing local arrays and for each guarded edit.

The language also has fixed procedures for rectangular products,
the two initial sweeps, one subsequent phase, and rebinding the input.
Their definitions specify both the computation and its internal
charges. Some charges bound a fixed sequence of scalar operations by
a constant. The interface provides no way to attach an arbitrary
cost to a user-supplied function. We analyze these evaluation rules
directly. In particular, the proof does not assume a compiler that
translates every procedure into the scalar fragment of \code{Code}.

The search stores numerical edits in direct-address
scratch space. It pays for each access, including the checks that
distinguish old data from current writes. We charge for the cells
touched, with no allocation or clearing pass over the full address
range. Section~\ref{sec:phasecost} describes the representation and
Section~\ref{sec:lean} gives sufficient capacities for reusing two
arrays of arbitrary initial contents.

\subsection{The two input treatments}\label{sec:width}

The common program takes $m$ ordered pairs, or $N=2m$ columns.
For Theorem~\ref{thm:main} it operates directly on the given matrix,
so $m=n$. For Theorem~\ref{thm:finite} it receives representatives
of identical pairs. In both cases $r\le N\le M$.

\paragraph{Width in the search bound.}
Consider any nonnegative integer $h$ satisfying
\begin{equation}\label{eq:fit}
                       32m\le 2^{(6+2h)r}.
\end{equation}
The parameter $h$ appears only in the analysis. The program neither
computes it nor allocates space for the power in \eqref{eq:fit}.
The search uses
$O(Nr(1+h))$ operations with a constant independent of $h$, as
shown in Section~\ref{sec:phasecost}. For every $m\ge1$ we can take
\[
   h=\left\lfloor\frac{\log_2 m}{r}\right\rfloor.
\]
Indeed $\log_2(32m)<5+(h+1)r\le(6+2h)r$ because $r\ge1$.
If $m\le 2^{br}$ for a given $b\in\mathbb N$, then $h=b$ is also
valid. These choices only change the bound on the same execution.

\paragraph{Representatives over a fixed finite field.}
Let $s=|F|$ and fix a list of the $s$ field elements. Initially give
every pair the name zero. For each row, each of the two column labels
and each listed element, test equality of that entry to the element
by subtraction and a zero test. A test refines the current classes
as follows. Initialize two arrays of length $n$, one per Boolean
outcome. For each outcome scan $j\in[n]$ in order, writing $j$ at its
old name in that array if the outcome agrees. In a final pass
replace each name by the contents of its slot in the appropriate array.
Each occupied slot now names its last writer. Different occupied
slots have different writers, so two new names agree exactly when
the old names and the test outcomes agree.

It follows by induction that the final classes are the identical
\emph{ordered} pairs of columns. Mark the fixed points of the name
array, one per class. Enumerate them in input order to form the
reduced input and record the inverse position at each marked index,
with sentinel $n$ elsewhere. Let $m$ be the number retained and
$N=2m$. The span of all columns is unchanged. An independent
selection contains at most one copy per class, and replacement by
representatives preserves independence and size. Conversely, any
reduced solution lifts by using just the marked indices. Since each
pair is a word of length $2r$ over $F$,
\begin{equation}\label{eq:size}
 r\le N\le 2n,\qquad m\le s^{2r},\qquad
 \lfloor(\log_2 m)/r\rfloor\le \lfloor 2\log_2 s\rfloor.
\end{equation}
In particular, \eqref{eq:fit} holds with $h=s$, since
$32m\le 2^{5+2sr}\le 2^{(6+2s)r}$. This is the choice used by
the formal proof for the finite-field program.

Here is the accounting for this reduction. For a fixed row, there
are $2s$ refinements, each using a constant number of passes over
$[n]$. Including the final compaction, the directory costs at most
$32+106n+r(9+2s(23+150n))$ by \code{Split.directory\_spec}.
Copying the two columns of each representative costs $3+m(6+35r)$
in total. To lift the answer, tabulate the $n$ bits by reading the
inverse positions and using false for an out-of-range position.
This costs $3+22n$. The outer control costs 26, including four for
rebinding the input. Adding these bounds with $1\le m\le n$ and
$r\ge1$ gives at most $(128+175s)(2n)r$ outside the reduced program
(\code{Split.overhead}).

\paragraph{A repeated pair.}
For the input $((e_0,e_1),(0,0),(e_0,e_1))$ over $\mathbb F_2$,
the uncompressed program takes the first pair. The directory keeps
the last copy and the zero pair. Lifting the reduced answer selects
the third pair. Both outputs have one marked position, which is
optimal since $r=2$. The \filelink{tests/Regressions.lean}{regression tests}
check both masks. A \filelink{examples/Paper.lean\#L54}{65-pair example}
also tests the original labels over $\mathbb Q$ and $\mathbb F_2$.

In the description of the common program, $A$ denotes its $r\times N$
input. An \emph{input pair} belongs to this matrix. An \emph{auxiliary
pair} is created during the search.

\subsection{One multiplication scheme for all dimensions}

Fix $\delta=\varepsilon/2$. The exponent needed here is
$\omega_F(1,\tfrac12,1)=2$. For the rectangular argument in
characteristic zero see Uzna\'nski~\cite{Uz}, and for the all-fields
bound see Amanov, van den Berg and Zuiddam~\cite[Theorem 1.2 and
Corollary 4.17]{AVZ}. We give the reduction to a fixed set of coefficient
tables because the large outer dimension in an update can greatly
exceed $r$.

\begin{lemma}\label{lem:rect}
One fixed bilinear scheme suffices to multiply an $a\times b$ matrix
by a $b\times c$ matrix for all $a,b\ge1$, $c\ge0$ and $b^2\le R$
at cost
\begin{equation}\label{eq:rect}
 O_{F,\delta}\bigl(R^\delta[ac+(a+c)b^2]\bigr).
\end{equation}
\end{lemma}
\begin{proof}
At weights $(2,2,1)$, in outer, outer, inner order, the benchmark in
the integer tensor witness theorem~\cite{OAI} is $4<2(2+\delta)$.
It supplies some $q\ge2$ and an integer decomposition of rank at most
$d<(q^2)^{2+\delta}$ with dimensions at least $q^2,q^2,q$.
Restrict to those dimensions and map the coefficients by
$\mathbb Z\to F$. The three tables satisfy the coefficient identity
\[
 \sum_{\alpha=1}^d L_{\alpha,ih}R_{\alpha,h'j}B_{\alpha,i'j'}
      =[i=i'][h=h'][j=j']
\]
for $i,i',j,j'\in[q^2]$ and $h,h'\in[q]$. Thus on two block grids
$X,Y$ of shapes $q^2\times q$ and $q\times q^2$ we form
\[
 P_\alpha=
 \left(\sum_{i,h}L_{\alpha,ih}X_{ih}\right)
 \left(\sum_{h',j}R_{\alpha,h'j}Y_{h'j}\right),
 \qquad (XY)_{i'j'}=\sum_\alpha B_{\alpha,i'j'}P_\alpha .
\]
Expansion preserves the order of the two factors. The identity
therefore holds for matrix blocks in every characteristic.

At outer size $u=(q^2)^j$ and inner size $q^j$, store every child
product once. All linear combinations, indexing and copies use
$O_{q,d}(u^2)$ operations per node, since the grid shape is fixed.
Hence $T(u)\le dT(u/q^2)+O_{q,d}(u^2)$ with $T(1)=O(1)$.
Dividing by $u^{2+\delta}$ makes the recursive coefficient strictly
less than one, so $T(u)=O_{F,\delta}(u^{2+\delta})$.
For a square output of side $p\ge1$, pad to the least such $u\ge p$.
Then $u\le q^2p$ and the inner capacity is at least
$\lceil\sqrt p\rceil$.

For $c>0$ put $U=\max(a,c)$. If $b^2\le U$, tile the outer
dimensions at side $p=b^2$, padding boundary tiles. The total area
before rounding to powers is
\[
 \lceil a/p\rceil\lceil c/p\rceil p^2
 \le (a+p)(c+p)\le 2[ac+(a+c)b^2].
\]
If $U<b^2$, use $p=U$ and split the inner dimension into
$\lceil b/\lceil\sqrt U\rceil\rceil\le2b/\sqrt U$ parts.
Their total output area is at most $2bU^{3/2}\le2b^2(a+c)$.
In either case $p\le R$, so each tile costs
$O_{F,\delta}(R^\delta p^2)$. The square root can be found by
successive square tests in $O(U)$ work in the second case.
Summing the partial products, cropping and writing the result fit
the area bound. The input and output copies cost
$O(ab+bc+ac+a+b)$, covered by \eqref{eq:rect} even when $c=0$
and we return $a$ empty rows. The only dimension entering the
slack factor is $R$.
\end{proof}

\paragraph{Choosing the tables over any field.}
The integer witness gives a terminating search for the constants
even when $F$ is infinite. Fix a rational $\eta=u/v$ with
$0<\eta<\delta$ and $u,v$ positive integers. At stage $j=2,3,\ldots$,
try all $2\le q\le j$ and all $d\ge1$ satisfying
$d^v<q^{4v+2u}$. For each such shape, enumerate triples of integer
coefficient tables with entries in $[-j,j]$. Check the displayed
identity over $\mathbb Z$. Each stage is finite. By the integer
witness theorem with slack $\eta$, after restriction to the desired
shape a valid triple occurs at a finite stage. Map its entries
to $F$. Addition and multiplication commute with this map, so the
identity survives, even in positive characteristic. All choices
precede $r,n,A$. This search specifies constants in principle and
is external to the evaluation of the program.

\subsection{Restoring a dictionary}

\begin{lemma}\label{lem:restore}
Given a valid exchange of $a$ old basis positions for $a$ new input
columns, the algorithm restores the ordinary dictionary at cost
\[
 O_{F,\delta}\bigl((1+a/\sqrt r)Nr^{1+\delta}\bigr).
\]
\end{lemma}
\begin{proof}
Store $D=B^{-1}A$ for \emph{all} input columns. A row is indexed by
a selected pair and an endpoint bit, or by a surviving singleton.
Each active row stores $m$ pairs of field elements. Scan the masks to
list the outgoing rows and incoming columns. Build inverse position
arrays for the row and column labels once for this exchange.

Visit the outgoing positions in order. On row $i$ choose the first
incoming column $j$ with $p=D_{ij}\ne0$. With $e_i$ the unit column,
apply the rank-one change
\[
 D\gets D+uv^\top,\qquad
 u=p^{-1}(e_i-D[:,j]),\qquad v^\top=D[i,:].
\]
Indeed $I+ue_i^\top$ sends the incoming column to $e_i$ and fixes
all $e_h$ for $h\ne i$. It is the inverse of the matrix obtained
from the identity by replacing column $i$ by $D[:,j]$. This proves
the dictionary invariant and explains why a previously inserted
column cannot be reused. Initially the exchange minor is nonsingular
by \eqref{eq:basicpf}. After a pivot the remaining minor is its
Schur complement at $p$, hence nonsingular. Induction ensures that
the required pivot always exists. Record the new owner of each
visited position.

Process panels of at most $b=\lfloor\sqrt r\rfloor+1$ pivots.
With $h$ pending updates, a probe reads the stored entry plus the
dot product of the $h$ corresponding factor entries. This costs at
most $32(h+1)$ by \code{UnitRestore.probe\_spec}. Capture the pivot
row and column from this same state before appending the new factors.
For a panel of $w$ pivots the incoming-column scans, factor arrays
and list appends cost in total
\[
 O\left((a+r+N)\sum_{h=0}^{w-1}(h+1)\right)=O(Nr),
\]
since $a\le r\le N$ and $w^2\le4r$. To apply all pending updates
at once, multiply the $r\times w$ and $w\times N$ factor matrices
and add the result to the stored table. With $R=4r$ the bracket
in \eqref{eq:rect} is $rN+(r+N)w^2\le9rN$, giving
$O_{F,\delta}(Nr^{1+\delta})$ per panel, including a partial panel.

There are $\lceil a/b\rceil$ panels. Evaluate the owner log once
per old row, at cost $O(r(1+a))$ in total. Locating the new rows
among the $r$ old positions and repacking their entries costs
$O(r^2+Nr)=O(Nr)$. This overhead also covers $a=0$.
\end{proof}

\subsection{Schedule of the algorithm}\label{sec:schedule}

At a phase boundary the dictionary has four arrays. Two are the
membership masks of $J$ and $S$. The third holds two rows of
$D$ for each selected pair, the fourth one row for each active
singleton. Missing rows have empty arrays. Each stored row contains
two field elements per input pair in pair order. Thus a phase
can reconstruct its input without access to the previous search.
Ties are broken by the fixed list orders. In particular, the roots
and the pairs each start in their index order.

The first layer handled by the long loop is
\begin{equation}\label{eq:cutoff}
 k_*=\max\left\{2,\left\lfloor\frac{\lfloor\sqrt{r-1}\rfloor+1}{2}\right\rfloor\right\}.
\end{equation}
Among integers $k\ge2$, precisely those with $k<k_*$ satisfy $(2k+1)^2<r$. A length with $(2k+1)^2=r$
is handled by the long loop. Capped square tests find
the unique $i$ with $i^2<r\le(i+1)^2$ in $O(r)$ cost.
The bounded search $\mathcal S(\theta)$ of Section~\ref{sec:hi}
either finds a shortest augmentation of length at most $2\theta-1$
(a hit), or certifies that none exists in that range (a miss).

\begin{procedure}{Algorithm 1\quad Maximum independent parity set over any field}
\item Given $m$ pairs in a rank-$r$ matrix $A$, set $J=\varnothing$,
$S=[r]$ and $D=A$. At every phase boundary $J$ is the current
selection, $S$ the surviving singletons and $D$ the dictionary.
\item Run the length-one and length-three sweeps in order
(Section~\ref{sec:early}). If $|S|<2$ or $r-|S|<4$, go to step 5.
\item For $k=2,\ldots,k_*-1$, call $\mathcal S(k+1)$.
On a miss continue. On a hit run Algorithm~2 on that search state,
then restore the dictionary of the returned endpoint by
Lemma~\ref{lem:restore}.
\item Repeat at most $\lfloor r/2\rfloor+1$ times.
Call $\mathcal S(\lfloor r/2\rfloor)$. On a miss break.
On a hit apply the single augmentation from the two paths,
drop the two root singletons and restore the dictionary.
\item Return the Boolean membership array of $J$, of length $m$.
\end{procedure}

\begin{procedure}{Algorithm 2\quad Block length $\ell=2k+1$ after a hit}
\item Keep the contact matrix and cut history. Remove zero-weight
cuts and eliminate auxiliary pairs split by no remaining cut.
Keep tight entries at each node
(Sections~\ref{sec:hi}--\ref{sec:expose}).
\item From children to parents, compute the bases of exposure
vectors and their witnesses for each positive cut (a shell).
Build the root table from maximal shells and direct pairs
(Section~\ref{sec:shell}).
\item Start with the empty principal minor. Visit each central
record once. Seek two positions at each lower level, ending at
distinct live singletons. Retain color merges on failure. On
success append the returned records and sources, update the
rectangles and refresh the cursors (Section~\ref{sec:root}).
\item Keep the chosen direct pairs and decode only the last
record of each used shell. For their combined pair support $P$
and spent singletons $\Sigma$, return
$(J\triangle P,S\setminus\Sigma)$.
\end{procedure}

\noindent
The invariant at the start of iteration $k$ in step 3 is
$\mathrm{Ready}_k(J)$. If step 3 hits, the length is exactly $2k+1$.
The output of Algorithm~2 is tight from $J$ and satisfies
$\mathrm{Ready}_{k+1}$, as proved in Section~\ref{sec:total}.
Only the final endpoint is used to restore the dictionary.
The algorithm needs neither $\nu$ nor an estimate of the number
of successes. For Theorem~\ref{thm:main}, call Algorithm~1 with
$m=n$. The following program gives Theorem~\ref{thm:finite}.

\begin{procedure}{Algorithm 3\quad Reduction over a fixed finite field}
\item Given $n$ pairs and a fixed enumeration of $F$, refine the
classes as in Section~\ref{sec:width}. Form the array of the $m$
representative indices and its inverse $d$, with sentinel $n$.
\item Copy both columns of each representative, in index order.
Run Algorithm~1 on this $r\times 2m$ matrix to obtain a mask $z$.
\item For $j\in[n]$, set the output bit to $z[d[j]]$ if $d[j]<m$
and to false otherwise. Return the resulting array of length $n$.
\end{procedure}

\begin{example}[Two gains at length five]\label{ex:path}
Use the edge representation from the introduction over any $F$.
Take two disjoint paths on six vertices each, together with seven
isolated edges on fourteen further vertices. Thus $r=26$ and $m=17$.
On each path put edges $12,34$ before edges $01,23,45$, with labels
local to that path. Greedy insertion chooses the two early edges on
each path and all seven isolated edges. Only four singletons remain.
Each path has a unique perfect matching, and it changes all five
edge decisions. A gain must perfect at least one path, so length
three fails. Since $5^2<26$, the short phase in Figure~\ref{fig:five} follows.
\end{example}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.06cm,y=.92cm,thick]
 \foreach \y/\lab in {0/{J},-1/{U}}{
    \node[left] at (-.5,\y) {$\lab$};
    \foreach \offset in {0,6.25}{
      \begin{scope}[shift={(\offset,\y)}]
       \draw[gray,densely dashed,thin] (0,0)--(5,0);
       \ifnum\y=0
         \foreach \i in {1,3}{\draw[ink,line width=1.9pt] (\i,0)--++(1,0);}
       \else
         \foreach \i in {0,2,4}{\draw[sea,line width=1.9pt] (\i,0)--++(1,0);}
       \fi
       \foreach \i in {0,...,5}{
         \draw[fill=white,ink] (\i,0) circle (2.3pt);
         \ifnum\y=0 \node[above=2pt,font=\scriptsize] at (\i,0) {$\i$};\fi
       }
      \end{scope}
    }
 }
\end{tikzpicture}
\caption{Solid edges are selected. The seven isolated edges are omitted.
The completed basis at $J$ is a permutation of the identity. Each
path contributes a permutation minor of order six. Their union is a
block diagonal minor of order twelve, so either first choice permits
the second. The phase changes ten pair labels, consumes four
singletons and raises the cardinality from 11 to 13. The
\filelink{examples/Paper.lean\#L83}{Lean example} checks the final
mask and counts one restoration.}
\label{fig:five}
\end{figure}

\section{The first two lengths}\label{sec:early}

The first phase builds a maximal selection. In a single pass over
its selected pairs, the second phase makes exchanges of one pair
for two until no such exchange is possible. Consider the ordered list
\[
       (e_0,e_1),\qquad(e_0,e_2),\qquad(e_1,e_3)
\]
of pairs of standard unit vectors. Greedy insertion takes the first pair and blocks
both others. Replacing it by the other two gives a gain of length
three. Their first columns recover the two directions lost in the
removal, while their second columns are independent modulo the old
span. We show how to expose this separation by a change of columns
within each incoming pair and maintain it through a sequence of gains.

\subsection{Greedy insertion with delayed changes of basis}

Start with the singleton basis and maintain the full table $D$ of all
$N$ input columns in current basis coordinates, initially $D=A$.
In particular, restricting to the nonbasic columns gives $C$.
Examine the $m$ pairs in index order. Copy the two columns of the
current pair in $D$ to an $r\times 2$ matrix $P$. Among the live
singleton rows $S$, find the first nonzero row of $P$, then the first
row independent of it. This succeeds exactly when $P[S,:]$ has rank
two. Indeed, the coordinates on $S$ represent the quotient by the
span of the selected columns. If either search fails, skip the pair.
This dependence persists under further quotients.
On success let $X=(x,y)$ be the two rows, let $E_X=(e_x,e_y)$,
and replace the two singleton slots by the new pair. Record the pair
index and both slots, remove $x,y$ from $S$, and update
\[
      D\ \gets\ D+(E_X-P)P[X,:]^{-1}D[X,:].
\]
The transformation sends $P$ to $E_X$ and fixes the coordinate
vectors outside $X$. Thus in the new table each member of the new
basis has its prescribed unit column. This proves the table invariant
and, by persistence of rejection, exhausts length one.

Set $b_1=1+\lfloor\sqrt{r-1}\rfloor=\lceil\sqrt r\rceil$.
Represent $D$ by a dense array plus fewer than $b_1$ pending outer
products. Before appending either term of the update, save both old
rows $D[X,:]$ and form both columns of the left factor. A full queue
is multiplied into the dense array immediately, even when the two terms
straddle a batch boundary. An entry with $p$ pending terms costs $4+8p$
in the scalar read rule. With $h$ insertions, column snapshots and
successful row snapshots read $2mr+2hN$ entries. The number of products,
including the final padded flush even for an empty queue, is
$\lfloor 2h/b_1\rfloor+1$. Since $2h\le r\le N$, the scans, snapshots,
and factor construction cost $O(Nr b_1)$. Each product has outer
dimensions $r,N$ and inner dimension $b_1$, so $b_1^2\le 4r$ and
Lemma~\ref{lem:rect} gives cost $O_{F,\delta}(Nr^{1+\delta})$
including padding and addition. Searching the records once per pair
to recover row labels and copying the output rows cost $O(mh+Nr)$.
Thus the first phase returns a full dictionary within $O_{F,\delta}(Nr^{3/2+\delta})$.

\subsection{Two coupled minors at length three}

Freeze the resulting sets $J_0,S_0$ and the dictionary $C$. Write $Y$ for
the unselected pair indices. For $j\in Y$, let $u,v$ be its columns in
$C$. If $u[S_0]=0$, put $(l_j,h_j)=(u,v)$. Otherwise take the first
$x\in S_0$ with $u_x\ne0$ and put
\[
            (l_j,h_j)=\bigl(v-(v_x/u_x)u,\ u\bigr).
\]
In both cases $l_j[S_0]=0$. Indeed, blocking length one implies
$u_xv_y-u_yv_x=0$ for every $x,y\in S_0$. Subtracting a multiple
of one column from its mate and ordering the two columns preserves
every exchange determinant on whole pairs up to sign. Form the two panels
\[
   U_{j,a}=-(l_j)_a \quad(a\in V(J_0)),\qquad
   H_{x,j}=(h_j)_x \quad(x\in S_0).
\]
The sign in $U$ follows the orientation used by the implementation.
In the example above $U=-I_2$ and $H=I_2$.

For a proposed cumulative exchange choose $I\subseteq J_0$,
$L\subseteq Y$ and $X\subseteq S_0$ with
$|I|=t$, $|L|=|X|=2t$. The proposed basis consists of
\[
       V\bigl((J_0\setminus I)\cup L\bigr)\ \sqcup\ (S_0\setminus X).
\]
The exchange matrix in the frozen dictionary has $4t$ rows and
columns. With the $l$ columns first, it has block form
\[
 \begin{pmatrix}
    -U[L,V(I)]^{\mathsf T} & *\\
    0                       & H[X,L]
 \end{pmatrix}.
\]
Both diagonal blocks are square. By the basis criterion in
Section~\ref{sec:metric}, the proposed basis is valid exactly when
both diagonal determinants are nonzero. Its selection then has $t$
more pairs and distance $3t$ from $J_0$, so it is tight from $J_0$
at length three.

Start with $I,L,X$ empty. Maintain the Schur complements of the
two selected minors in the original panels, initially the panels
themselves.
For a panel $M$ with a nonsingular pivot on two rows $R$ and two
columns $Q$, use the full-size update
\begin{equation}\label{eq:panelpivot}
 M \ \gets\ M-M[:,Q]M[R,Q]^{-1}M[R,:].
\end{equation}
It zeros the used rows and columns. On the others it gives the Schur
complement. Henceforth $U,H$ denote the current panels.

\paragraph{Sweep.}
Visit each $i\in J_0$ once, in order. With $Q=V(\{i\})$, seek distinct
$j,k\in Y$ and distinct live $x,y\in S_0$ satisfying
\begin{equation}\label{eq:earlytest}
 \det U[\{j,k\},Q]\ne0,\qquad
 \det H[\{x,y\},\{j,k\}]\ne0.
\end{equation}
On failure proceed to the next $i$. On success record
$(i,j,k,x,y)$, adding $i$ to $I$, $j,k$ to $L$ and $x,y$ to $X$.
Apply \eqref{eq:panelpivot} to both indicated pivots and clear the
two singleton bits. Used labels have zero rows or columns and cannot
pass a later test.

For each panel the determinant of the enlarged minor is, up to sign,
the product of the previous determinant and the corresponding
determinant in \eqref{eq:earlytest}. Thus success gives a valid
basis and a gain of length three. Successive Schur complements agree
with eliminating the whole cumulative minor, so the invariant holds
inductively. Conversely, Lemma~\ref{lem:residual} forces any
length-three gain from the current selection to remove an unused
member of $J_0$ and add two unused members of $Y$.
Lemma~\ref{lem:tightspan} supplies two live singleton rows.
The enlarged basis passes both determinant tests. It remains to
find such tests efficiently and justify visiting each $i$ only once.

\subsection{How to compare two columns}

A row $j$ of $U$ is active when $H[:,j]\ne0$. Skip a request if
either queried column of $U$ vanishes on the active rows, since only
active rows can pass the lower test. Give each row its own
color initially. For active rows, equal colors certify proportional
columns of $H$. Different colors need not certify independence.
For a fixed $Q$, we need two active rows of different colors with
independent restrictions to $Q$. For each proposed pair, test the
second determinant of \eqref{eq:earlytest} on live singleton rows.
At that level every live row has a distinct color. We can therefore
use the same selection rule on both panels. If the lower test fails,
the two nonzero columns of $H$ are proportional. Merge the two
upper row colors and retry. Store all these merges even when the
upper test eventually fails.

\begin{lemma}[Ordered selection]\label{lem:cursor}
Consider a panel on an ordered active row set. Write $w_i$ for row $i$
on the two queried columns and $[i,j]=\det(w_i,w_j)$, with the vectors
stacked as rows. The following rule finds a pair $e,f$ with $[e,f]\ne0$
and distinct colors whenever one exists.
\begin{enumerate}
\item Take the first $\alpha$ with $w_\alpha\ne0$. Find the first
$\gamma$ with $[\alpha,\gamma]\ne0$, and the first $\beta$ with
$w_\beta\ne0$ of color different from $\alpha$. Fail if any is missing.
\item If $[\alpha,\beta]\ne0$, return $(\alpha,\beta)$. Otherwise
return $(\alpha,\gamma)$ if the colors of $\alpha,\gamma$ differ,
and $(\beta,\gamma)$ if they agree.
\end{enumerate}
Suppose a successful update uses these rows in \eqref{eq:panelpivot}
and the new active set is a subset of the old one omitting both pivot
colors. Every column's zero prefix on the old active order remains zero
on the surviving rows of that prefix.
\end{lemma}

\begin{proof}
Missing a required row means that all rows vanish, the rank is at most
one, or all nonzero rows have one color. In the last branch $w_\beta$
is a nonzero multiple of $w_\alpha$, which proves the choice rule.
For a surviving row $i$ the multipliers of pivot rows $e,f$ are
$[i,f]/[e,f]$ and $[e,i]/[e,f]$. Each is zero if $i$ precedes its
corresponding pivot. For $(\alpha,\beta)$ this follows from the two
first-nonzero tests, since $i$ has a different color from $\alpha$.
For $(\alpha,\gamma)$ it follows from the definitions of $\alpha,\gamma$.
For $(\beta,\gamma)$ the color of $\gamma$ is that of $\alpha$.
If $i$ precedes $\beta$, its different color forces $w_i=0$.
If $i$ precedes $\gamma$, then $[\alpha,i]=0$, so $[\beta,i]=0$
because $w_\beta$ is proportional to $w_\alpha$. Thus a surviving row
uses only rows at or before its position, proving prefix preservation.
\end{proof}

Because a valid answer cannot use two rows of the same color, the
rule can fail only when the coupled test has no answer. Each failed
lower test reduces the number of colors. This proves termination and
correctness for the current panels.

Copy the two queried columns just once. During retries keep
$\alpha,\gamma$ fixed and resume the search for $\beta$ \emph{at}
the previous hit. All earlier misses persist because colors only
merge. The hit itself may remain valid, for instance if
$(\alpha,\gamma)$ failed and $\beta$ belongs to a third class.
Each failed proposal merges one class with the current class of
$\alpha$. Thus only one class grows during a query. Mark the original
color names of the two proposed rows and give all marked names a
common representative, using the first proposed row's current color
read before marking. One pass at the end writes the new colors.
This takes linear work in the number of rows plus constant work per
retry, excluding the lower tests.

\paragraph{Why failure persists.}
The update of $H$ is a common linear map on its columns. It preserves
zeros and proportionality and kills both pivot columns and their entire
proportionality classes. Thus the hypothesis on surviving rows in Lemma~\ref{lem:cursor}
holds in $U$, and it holds in $H$ by deletion of the two singletons.
For a rejected $i$, consider $U[:,Q]$ on active rows. Either it has
rank at most one or its nonzero rows lie in a single proportionality
class of $H$. Indeed, in rank two an independent pair must have
proportional $H$ columns, and every other nonzero row is independent of
at least one of the pair. Rank at most one persists since the pivot
rows are active and the active set shrinks. In the other case, if a
later pivot misses the class, both pivot rows vanish on $Q$. Thus
the two queried columns are unchanged, and all surviving nonzero
rows still have proportional $H$ columns. If the pivot meets the
class, it meets it in only one row, since its $H$ columns are
independent. The class disappears and each surviving row, formerly
zero on $Q$, receives a multiple of that one row. The resulting
rank on $Q$ restricted to the surviving rows is at most one. Hence a rejected $i$ never becomes
feasible. An accepted $i$ has zero columns after its pivot. The
converse in the sweep argument now excludes any remaining gain of
length three.

\subsection{Charging the sweep}

Use the original indices for singletons and incoming pairs and,
with zero-based indices, $2i+a$ for endpoint $a\in\{0,1\}$ of old
pair $i$. A scan of the masks gives the ordered lists without sorting.
For the initial panels scan $S_0$ once per pair for the ratio,
then fill all entries, at total cost $O(Nr)$. Each column stores a cursor
at its first nonzero active row, or at the end. After each success refresh
$H$ first and then $U$, retesting the stopping rows. By
Lemma~\ref{lem:cursor} every skipped position is charged once, with
one additional test per column per refresh. There are $O(r)$ upper
comparisons. Each lower comparison succeeds or reduces the number of
colors on $Y$, so there are $O(r+m)$ lower comparisons. Their lengths
are bounded by $m$ at the upper level and $r$ at the lower level.
Including cursor maintenance, all retries and the gathering of two
pivot rows and columns per success, this gives $O(Nr)$ scalar accesses
before charging for pending terms.

For each panel gather $M[:,Q]$ and $M[R,:]$ before changing any
entries. Store $M[:,Q]M[R,Q]^{-1}$ and $M[R,:]$ as two columns
and two rows of pending factors. Subtract their product when reading
the affected entries. Each panel collects the two outer
products of a success together. Full batches have $1,2,3,\ldots$
successes. Subtract the product of a full batch from the stored panel
and empty its buffer. After $t$ successes, with $f$ completed batches
and $p$ outstanding successes,
\begin{equation}\label{eq:triangular}
      t=f(f+1)/2+p,\qquad 0\le p\le f.
\end{equation}
A buffered scalar read costs $21+24(2p)$, hence $O(1+\sqrt t)$.
Rebuilding the inverse index arrays for both panels costs $O(N+r)$ per
success, also within $O(Nr)$ in total. For a panel of size $a\times c$
we have $2t\le\min(a,c,r)$, since every success consumes two new rows
and columns. A completed batch $u$ has inner dimension $2u$ with
$(2u)^2\le8t\le4\min(a,c,r)$. Lemma~\ref{lem:rect} with
$R=4r$ gives $O_{F,\delta}(ac\,r^\delta)$ per full batch, including
data movement. There are at most $\sqrt{2t}$ such batches and the
two panels have total area $|Y|(2|J_0|+|S_0|)\le mr$. The last
incomplete batch is already accounted for in the reads. Its factors
can be discarded, since the output uses only the recorded indices.
The sweep therefore costs $O_{F,\delta}(Nr^{1+\delta}\sqrt{1+t})$,
including the case $t=0$.

Finally apply the records to the masks and update the ordinary
dictionary from the phase entrance in one call to
Lemma~\ref{lem:restore}, exchanging $4t$ rows in
$O_{F,\delta}((1+4t/\sqrt r)Nr^{1+\delta})$ work.

\begin{proposition}\label{prop:prefix}
The first two phases cost $O_{F,\delta}(Nr^{3/2+\delta})$ and return
a completed basis with no augmentation of length below five. For every
independent $T$, the resulting selection $J$ satisfies
\[
                 2|T|+|J\cap T|\le3|J|.
\]
\end{proposition}
\begin{proof}
The cost bound follows by summation using $2t\le r$. The first
phase establishes $\mathrm{Ready}_1$. Each length-three gain preserves
this by Lemma~\ref{lem:residual}, and the second sweep excludes
length three. Since lengths are odd, $\mathrm{Ready}_2$ follows. When
$|T|>|J|$, \eqref{eq:compare} gives
$5(|T|-|J|)\le |J\triangle T|=|T|+|J|-2|J\cap T|$.
Rearranging gives the claim. For $|T|\le |J|$ it is immediate.
\end{proof}

The scalar routines are \code{UnitOne.run} and \code{UnitSecond.run}.
The latter calls \code{HI.Carry.opening}. Its formal bound
\code{opening\_le} uses the common budget for the long searches,
which includes a logarithmic factor. The estimate here counts the
two panels directly.

\section{What a synchronized search certifies}\label{sec:hi}

The search of Hamada and Iwata (HI)~\cite{HI} maintains a changing
dictionary. We stop it either at the first eligible contact between
different trees or at a prescribed horizon. The two outcomes provide more than a
shortest augmentation or a lower bound on its length. The table at
stopping time and its history of blossoms constrain \emph{every
nonzero matching term} in each minor of the prescribed size and
distance. We will use this property even for a minor whose terms cancel.

\paragraph{Which matrix changes during a phase?}
Keep the ordinary dictionary $D$ of the initial selection $J$
until the phase ends. The search edits a working copy of its
nonbasic part. At a short hit we extract a fixed alternating matrix
$\widehat K$ from this copy. Sections~\ref{sec:expose} and~\ref{sec:shell}
use $\widehat K$ to build a second fixed matrix $M$ whose indices
represent local choices. In Section~\ref{sec:root} the principal
index set chosen in $M$ grows, and we update its Schur complement.
The set of input pairs decoded from these indices can change even
inside a previously used block. We restore $D$ just once, from the
last decoded set. Section~\ref{sec:phasecost} bounds the cost of
the search and extraction.

\subsection{Search with a finite horizon}

Write $C^*$ for the working rectangular table, initially $C$. Its
graph has an undirected edge, called a \emph{contact}, for each
nonzero row--column entry. Mate relations are separate. Input pairs
have both ends on the same side of the table. Each new auxiliary pair
has one end on each side.

Each singleton $s$ starts a tree with path $P(s)=(s)$. A label at $x$
consists of a simple path $P(x)$ from its root to $x$. After the root,
the path lists whole pairs consecutively, entering each by a contact
from the preceding position. Its level $a(x)$ counts only input pairs.
Upon discovering a pair we name the first endpoint entered its
\emph{upper} vertex and the mate its \emph{lower} vertex. For an
auxiliary pair these are the \emph{bud} $b$ and \emph{tip} $t$.
Write $\rho$ for the predecessor of the upper vertex, using the same
notation at its mate. The predecessor edges and mate edges form the
search forest. A block is a maximal current blossom, an unmerged
discovered pair or a singleton.

Order the labels by increasing level and then by insertion within the
level, subject to the tip rule below. Denote this order by $\preceq$.
The scan list $V_i$ retains this order at level $i$ and omits tips
and retired vertices, which keep their labels.

\paragraph{Bounded search $\mathcal S(\theta)$.}
Fix the input order, putting basic endpoints first, and an order of
the roots. Start with these roots in $V_0$. For $i=0,\dots,\theta-1$
perform the following two scans in order.
\begin{enumerate}
\item \textsc{Grow}. For each $c\in V_i$, inspect the original
endpoints $g$ on the opposite side in order. At a nonzero contact
with an undiscovered pair $\{g,\bar g\}$, set $\rho(g)=c$ and give
$\bar g$ path $P(c)g\bar g$ and level $i+1$. Append it to $V_{i+1}$.
If $c$ also touches $\bar g$, perform the immediate insertion described
below.
\item \textsc{Join}. In increasing order of $h=i+1,\ldots,2i+1$,
scan $x\in V_h$ and, for each $x$, $y\in V_{2i+1-h}$. At a current
nonzero entry joining different blocks, return $(i,x,y)$ and the
current state if the roots differ. If the roots agree, perform
$\operatorname{Blossom}(x,y)$ and continue the scan. Skip zero
entries and contacts internal to one block.
\end{enumerate}
Read the current end of each list, including new entries appended
during the scan. If no \textsc{Join} returns in these rounds,
report a miss immediately. A short phase at
$\ell=2k+1$ uses $\theta=k+1$. In the long part $\theta=\lfloor r/2\rfloor$.

\paragraph{Blossoms.}
Write $P(x\mid z)$ for the suffix strictly after $z$. In \textsc{Join} take the last
vertex $c$ of $P(x)$ whose block meets $P(y)$ and the last $c'$ of
$P(y)$ in that block. Let $U$ be the union of the blocks touched by
$P(x\mid c)$ and $P(y\mid c')$. If $c\ne c'$, include the common
block in $U$ and inherit its auxiliary pair $(b,t)$, leaving the
table and old paths unchanged. Two distinct labeled exits are
impossible in a singleton or an unmerged pair. If $c=c'$, insert a
fresh pair. In this case both suffixes are nonempty during
\textsc{Join}, as justified below. Let $g$ be the first vertex of
$P(x\mid c)$. In the immediate case of \textsc{Grow} use the
discovered $g$ and $U=\{g,\bar g\}$ instead.

For a fresh insertion let $(u,v)$ be the edge $cg$ in row--column order and
$\alpha=C^*_{uv}$. Let $l$ be column $v$ restricted to the side of
the boundary of $U$ containing $u$, and $w^\top$ row $u$ restricted
to the side containing $v$, padded by zeros. In old, new order the
updated table is
\begin{equation}\label{eq:hi-insert}
  \begin{pmatrix}
    C^*-l\alpha^{-1}w^\top&-l\alpha^{-1}\\
    \alpha^{-1}w^\top&\alpha^{-1}
  \end{pmatrix}.
\end{equation}
The tip is on the row side if $c$ is a row, and on the column side
otherwise. The bud is on the opposite side. The Schur complement of
the last entry is exactly $C^*$. The correction changes only entries
across the boundary. In particular $g$ loses all old outside neighbors
and $c$ loses all old inside neighbors. Among old vertices the new
tip sees exactly the former inside neighbors of $c$, and the bud
sees exactly the former outside neighbors of $g$. Retire $g$, splice
$bt$ immediately after $c$ in every path meeting $U$, set
$P(t)=P(c)bt$, and insert $t$ just after $c$ in the label order at
level $a(c)$. Set $\rho(b)=c$ and redirect predecessors equal to $c$
inside $U$ to $t$. Add $b,t$ to $U$.

For \textsc{Join}, take the previously unlabeled vertices $z$ of
the two \emph{old} suffixes. Using the paths after any splice but
before assigning new upper labels, set on the $x$-arm
\[
 P(z)=P(y)\,\operatorname{rev}(P(x\mid z))\,z,\qquad
 a(z)=2i+1-a(\rho(z)).
\]
Interchange $x,y$ on the other arm. Insert this batch in decreasing
predecessor order, breaking a tie in favor of the retiring vertex.
Append the nonretired labels to their lists. In immediate
\textsc{Grow}, the two resulting paths are instead
$P(\bar g)=P(c)btg\bar g$ and $P(g)=P(c)bt\bar g g$.
Both levels are $i+1$ and $\bar g$ precedes $g$. Only $\bar g$
enters a list. In every case make $U$ a block and record the cut
$U\setminus\{b\}$ at time $2i+1$.

\subsection{The contact and the absence of cancellation}

We use the forest and path invariants of HI
\cite[Sections 4.3--4.5]{HI}. To relate the conventions explicitly,
the single-root reduction in \cite[Eq.~(10)]{HI} introduces a root
$s_0$, a column pair $q,\bar q$, and, for each $s\in S$, a new row
$\bar s$ paired with $s$. Its only new nonzeros are unit entries
$s_0q$ and $\bar s\bar q$. Thus $P(s)=s_0q\bar q\bar s s$.
Original levels and round indices increase by two, and the tested
sum increases by four. Choose the same order for the original roots.
Until the first eligible inter-tree contact the added prefix cannot be absorbed
by a merger within a branch. The original root is its only labeled
exit into that branch. The entrance retired by any such merger has
no contact with the added prefix, so \eqref{eq:hi-insert} introduces
none. Removing the added prefix gives exactly the forest rules.

Here are the particular invariants needed in the sequel.
\begin{enumerate}
\item Contracting the blocks in the search forest gives a forest.
Each discovered nonsingleton block has one unlabeled vertex, its
upper entrance. Paths entering the block at $z$ begin
$P(\rho(z))z\bar z$. The two arms beyond a last common block meet
disjoint sets of blocks. In a fresh insertion every path meeting the
old $U$ therefore has prefix $P(c)$
\cite[Lemmas 4.5, 4.6, 4.8 and Corollary 4.9]{HI}.
\item For either endpoint $v$ of a discovered pair and any labeled
neighbor $w$ we have $\rho(v)\preceq w$. A nonretired upper vertex
has its mate nonadjacent to its predecessor
\cite[Lemma 4.18]{HI}. Tips and retired vertices have no neighbors
outside their creation block. Indeed at creation this follows from
\eqref{eq:hi-insert}, and every later insertion takes whole blocks.
A vertex with no contact across the insertion boundary has unchanged
contacts and acquires no new neighbors.
\item In a fresh insertion during \textsc{Join}, every inside
neighbor of $c$ is an unlabeled upper entrance with predecessor $c$.
In fact ancestry gives $\rho(v)\succeq c$ for inside vertices.
For a neighbor equality follows from the preceding property, and
the lower mate is excluded. Such an upper vertex is the entrance
of a block immediately below $c$, hence the first vertex on one
of the arms \cite[Lemmas 4.13--4.16, Claim 4.19 and Lemma 4.61]{HI}.
If one arm were empty, the labeled endpoint of the other arm would
itself be such a neighbor. Thus there are exactly two entrances,
one per arm. In immediate \textsc{Grow} the two contacts are instead
to the two ends of the discovered pair.
\item A path to a scanned vertex decomposes as
\[
 L(z_1)y_1L(z_2)\cdots y_{b-1}L(z_b),\qquad
 z_j=\rho(y_j)\prec z_{j+1},\qquad z_b=x
\]
for terminal vertex $x$. The $y_j$ are upper vertices, and no $z_j$
is retired. Each $L(z)$ is an odd fragment in the current block of
$z$, ending at $z$. Any member with a neighbor \emph{outside that
block} has rank at most $z$. Different fragments on one path have
no contacts. For any upper vertex $v$ with $z\preceq\rho(v)$,
$L(z)$ cannot touch $v$ except at $z$ when $z=\rho(v)$.
Finally $L(z)\setminus\{z\}$ has a unique perfect matching of
contacts \cite[Lemmas 4.23--4.29]{HI}. Here the ordinary upper
fragment is the suffix after the last vertex still unlabeled or
ranked above its endpoint after the batch. For a retiring entrance
take the suffix after the bud. Roots, tips and plain lower labels
have one-vertex fragments. The immediate lower fragment is $tg\bar g$.
\end{enumerate}

We spell out the scan consequence of these properties
\cite[Lemmas 4.20--4.22]{HI}. At round $i$ every labeled contact
across blocks has level sum at least $2i+1$. Every labeled neighbor
of an undiscovered pair has level at least $i$. Initially both
statements hold because all roots are rows. In \textsc{Grow}, each
new lower label has level $i+1$. In an immediate insertion both
new endpoints have level $i+1$ and every changed old entry involves this
pair. Any old labeled outsider newly touching the pair formerly
touched $g$, so has level at least $i$. No contact to another
undiscovered pair from a processed level-$i$ vertex can be created.
Consequently after \textsc{Grow} the neighbor bound for an
undiscovered pair is $i+1$.

In \textsc{Join}, an upper vertex with predecessor level $a$ receives
level $2i+1-a$. On the $x$-arm ancestry gives $a\le a(\rho(x))$
and the contact $xy$ gives $a(\rho(x))\le a(y)$. On the other arm the same level bound follows from ancestry
up to $y$. A splice preserves predecessor levels. Thus the new
label has level at least $h$ and, at equality, follows $x$ in
$V_h$. Every old labeled neighbor has level at least $a$. This
holds even for a newly created entry, since its inside endpoint
was one of the two entrances at $c$ and its outside endpoint
formerly touched $g$. Two new upper labels have sum at least
$2i+2$. New tips have only internal contacts, and new buds are
unlabeled. Hence the bound for undiscovered pairs persists, and
no new eligible contact is behind the scan. After a completed
\textsc{Join} no labeled contact of sum $2i+1$ remains across blocks. Even labeled
levels are rows and odd ones columns, because each input pair
changes the side of a path endpoint while an auxiliary pair
preserves it. Thus the next possible sum is $2i+3$, proving the
bounds by induction, including a partial last round.

\begin{lemma}[A positive contact]\label{lem:hi-hit}
A return $(k,x,y)$ gives an augmentation of length $2k+1$ by taking
the two roots and the input pairs on $P(x)$ and $P(y)$.
\end{lemma}
\begin{proof}
We give the matching argument of \cite[Corollary 4.31]{HI} in
the forest notation. The paths lie in distinct trees and are disjoint.
Their concatenation, reversing the second path, has a perfect matching of nonzero entries
by pairing consecutive positions starting at the first root. To see
uniqueness, first consider two vertices in fragments on opposite
arms. An edge between them must be $xy$. Indeed their levels are
bounded by the two terminal levels. Equality of both levels is
forced by the sum bound, and within those levels the first contact
rule forces equality of both slots. A vertex of higher rank sealed
inside a block cannot contribute such an edge. In particular both
endpoints of a cross-fragment edge are eligible for scanning,
since neither tips nor retired vertices can touch another tree.

Assemble the two last fragments first. Each has odd size, so their
only connecting edge $xy$ is forced. Now attach the earlier fragments
with their separators in decreasing order of their terminal ranks.
When $L(z)$ and its separator $v$ are attached, no vertex of $L(z)$
can meet an already attached separator, whose predecessor is later
than $z$. Nor can it meet an already attached fragment. Thus $zv$
is forced by odd cardinality, and the internal matching after deleting
$z$ is unique. This proves uniqueness on the path vertices.

Every auxiliary pair occurs wholly on or wholly off the paths. An
omitted tip has no neighbor on them by coherence
\cite[Lemmas 4.11--4.12]{HI}. More precisely, a path missing the
tip avoids its entire creation block. At insertion any path
meeting this block acquires the tip. Reversal at an
unlabeled entrance preserves this property because the inclusive
suffix shares no block with the discarded prefix. Also an older tip
cannot touch a later auxiliary vertex. Its contacts were confined at
creation and all later mergers take whole blocks. Hence the oldest
omitted tip must match its bud. Repeating forces all omitted pairs.
The full minor, including every auxiliary pair, has a unique nonzero
term. Reversing \eqref{eq:hi-insert} preserves nonsingularity. Removing
the auxiliary pairs leaves precisely the two singleton rows and
$a(x)+a(y)$ input pairs, as claimed.
\end{proof}

\subsection{Freezing the table and pricing its cuts}

Freeze the table just before acting on the first eligible inter-tree contact,
in round $k$. On a miss freeze after the last completed round and
put $k=\theta$. In both cases $\ell=2k+1$. Use every cut recorded
up to this point. They form a laminar family. Each merger takes whole
blocks and excludes only a fresh bud or one already excluded from the
cuts it inherits. Each new cut contains at least one input pair and
strictly enlarges the set of input pairs of each cut it contains.
Indeed in ordinary \textsc{Join} two different blocks meet, each
containing an input pair unless it is a singleton. A singleton can
only be the common exit and is then outside the merged block, with
two nonempty arms. Immediate \textsc{Grow} starts a new cut on a
previously undiscovered pair.

Adjoin a root $R$ containing every vertex, with time $D_R=\ell$.
Write $D_H$ for the recorded time of each proper cut $H$. Times
weakly increase toward $R$. Let $H(x)$ be the smallest node containing
$x$, called its owner, and $H(x,y)$ the smallest containing both
$x$ and $y$. Define the final levels by
\[
 f_x=
 \begin{cases}
 a(x)&\text{if $x$ is labeled},\\
 \ell-a(\rho(x))&\text{if $x$ is the unlabeled entrance of a block},\\
 k+1&\text{if the pair of $x$ is undiscovered}.
 \end{cases}
\]
We claim the following properties of the full table.
\begin{enumerate}
\item Singletons lie directly at $R$ with level zero. Input mates
have the same owner $H$ and level sum $D_H+1$. Each cut splits
exactly one auxiliary pair, with tip $t_H$ inside and bud $b_H$
outside. Writing $p_H=f_{t_H}$, we have
\[
 0\le p_H\le (D_H-1)/2,\qquad
 p_H\le f_x\le D_H-p_H\quad(x\in H).
\]
For a tip $t$ and bud $b$, $f_t+f_b=D_{H(t,b)}$.
\item Every nonzero entry $xy$ satisfies
\begin{equation}\label{eq:hi-slack}
 f_x+f_y\ \ge\ D_{H(x,y)} .
\end{equation}
\end{enumerate}

For the first assertion, the excluded bud is the only unlabeled
vertex of its new block. Thus every member of a recorded cut already
has its final level. Mates in an input pair stay together. A pair discovered
from level $a$ has levels $a+1,D_H-a$ at its first merger, or the
same formula with $H=R$ if unmerged. Undiscovered pairs satisfy the
sum directly. Each cut splits just its designated auxiliary pair.
The tip retains the level of its predecessor at insertion. The bud
receives the complementary level when first absorbed without
inheritance, or by the convention at $R$. Redirecting a predecessor
through a new tip preserves its level.

For the range bound, a fresh tip is created at a predecessor level
at most the current round index. In \textsc{Join} this follows from
the bound by $a(y)$ in the scan argument. Inheritance preserves
the tip. All remaining pairs in the block are below this tip in
the predecessor tree, so their predecessor levels are at least
$p_H$ by ancestry. For each such pair its possible levels are
$a,a+1,2i'+1-a$, where $a$ is the relevant predecessor level and
$i'$ the round of assignment, with
$p_H\le a\le i'\le (D_H-1)/2$. Each is in the asserted range.

For \eqref{eq:hi-slack}, first suppose $H=H(x,y)\ne R$. Entries
inside the block formed at $H$ cannot change later. If both ends
were labeled before the merger, they were in different blocks,
since two labeled vertices of the same old blossom already lie in
its cut, and an unmerged pair has only one label. Their entry was
unchanged, so the scan bound applies. For a newly labeled upper
vertex of predecessor level $a$ the new level is $D_H-a$ and an
old labeled neighbor has level at least $a$, including when an
excluded bud is now absorbed. Two new upper levels already sum
to more than $D_H$. A new tip at level $a(c)$ meets inside the
cut only the heads of the two arms, both at level $D_H-a(c)$.
In immediate \textsc{Grow} it meets the two new input labels at
$i+1$ instead. These cases exhaust the entries internal to $H$
that are not internal to any earlier cut.

At $R$, two labeled ends with no common proper cut again belong to
different blocks. Apply the scan bound with index $k$, which on a
miss is the bound for the next round. A pending entrance uses the
predecessor inequality against any labeled neighbor. An undiscovered
pair has no labeled neighbor below $k$, and any two unlabeled ends
both have level at least $k+1$. This proves \eqref{eq:hi-slack}.

Give $H\ne R$ weight $\lambda_H=(D_{\mathrm{par}(H)}-D_H)/2$
and vertex $x$ price $\pi_x=f_x-D_{H(x)}/2$. Let
$\Delta(x,y)$ be the sum of weights of cuts separating $x,y$.
These are rational counts, independent of the field. Telescoping gives
\[
 \pi_x+\pi_y-\Delta(x,y)=f_x+f_y-D_{H(x,y)} .
\]
Discard cuts of weight zero. This preserves all owner and common
ancestor \emph{times}. Call each remaining proper cut a \emph{shell}.
We may now eliminate, by Schur complementation, auxiliary pairs split
by no shell. We justify the pivots and the two structural properties
needed after this elimination.

First, any union of complete auxiliary pairs alone has a unique
nonzero matching term. Its oldest tip must use its own bud since
it has no contact with any later auxiliary vertex. Repeat this
argument after deleting the pair. Thus every such principal submatrix
is nonsingular. Taking the ratio of determinants before and after
adding one pair to an eliminated set shows that every next pivot
exists, and that each surviving pair retains a nonzero tip--bud
entry. In particular elimination of the remaining pairs can follow
that of the discarded pairs. The Schur complement in stages agrees
with undoing all insertions in reverse order.

Second, for a discarded pair $(b,t)$ we have
$\pi_b+\pi_t=\Delta(b,t)=0$. A new contact $xy$ requires old contacts
$xb,ty$ or $xt,by$. In the former case
\[
 \pi_x+\pi_y\ \ge\ \Delta(x,b)+\Delta(t,y)
 \ \ge\ \Delta(x,y),
\]
and the other case is symmetric. Thus \eqref{eq:hi-slack} persists.
Also no two tips become adjacent, since a new tip--tip contact would
require an old one. For any shell $H$ a tip inside $H$ has no outside
neighbor except possibly its own bud. This holds initially by the
creation-block property. In an elimination a surviving tip inside
$H$ can gain a neighbor only through the deleted bud, which must
therefore lie inside $H$. Its deleted mate lies there too, since no
shell splits the deleted pair. That mate cannot touch any surviving
outside vertex by induction. This proves the assertion throughout.

Let $T$ comprise the remaining auxiliary endpoints and $\widehat K$
be the alternating matrix of the reduced table. Then $\widehat K[T]$
is nonsingular and its Schur complement is $K_{\rm in}$. If a shell
$K$ is a child of $H$, either it inherits the same split pair as $H$,
or $b_K$ is owned by $H$ and $f_{b_K}=D_H-p_K$. There is at most
one child of the first kind and none at $R$. Indeed a cut
containing a bud contains its tip as well, and all cuts splitting
a fixed pair form a chain. If $b_K\in H$ it cannot lie in another
child, which would then also contain $t_K$.

The depth is at most $k$ below $R$ because every surviving step
decreases time by at least two. Thus the sum of shell sizes is
$O(Nk)$, even counting auxiliary names before elimination. To see
the bound on names, start all unseen endpoints separately. Each
discovery (including any immediate insertion) or ordinary merger
decreases the number of blocks meeting input endpoints. There are at most $N$ such
changes and at most one fresh pair per change.

\begin{lemma}[One crossing for the entire support]\label{lem:one-crossing}
Let $U$ consist of $2a$ singletons and $L$ complete input pairs. For
each nonzero matching term $M$ of $\operatorname{Pf}\widehat K[U\cup T]$,
let $\partial_M H$ be the set of its edges crossing $H$. Then
\begin{equation}\label{eq:one-crossing}
 L-a\ell =
 \sum_{xy\in M}(f_x+f_y-D_{H(x,y)})
 +\sum_{H\ne R}\lambda_H(|\partial_M H|-1).
\end{equation}
Both sums are nonnegative. For $L=a\ell$ every edge is tight in
\eqref{eq:hi-slack} and every shell is crossed exactly once.
\end{lemma}
\begin{proof}
An input pair contributes one to the price sum and a singleton
$-\ell/2$. Each auxiliary pair contributes the total weight of
the shells splitting it, counting each shell once overall. Sum
the same prices along $M$ to get \eqref{eq:one-crossing}. Inside
each shell the support is odd, since it contains exactly one
split tip and otherwise only whole pairs.
\end{proof}

Up to a fixed ordering sign the Pfaffian just used equals
$\operatorname{Pf}\widehat K[T]\operatorname{Pf}K_{\rm in}[U]$.
Indeed, after putting $T$ first, simultaneous block row and
column elimination is a congruence of determinant one with diagonal
blocks $\widehat K[T]$ and $K_{\rm in}[U]$.
If any gain were shorter than $\ell$, take a shortest one, of
length $d<\ell$. Apply Lemma~\ref{lem:tightspan} at length $d$.
Its completion gives $a=1$, $L=d$ and a nonzero Pfaffian. Some
matching term must then be nonzero, contradicting $d-\ell<0$ in
\eqref{eq:one-crossing}. Thus a miss rules out every length below
$2\theta+1$, and Lemma~\ref{lem:hi-hit} gives a shortest augmentation
on a hit.
The long search horizon suffices since a shortest augmentation
of length $d$ exchanges $d+1\le r$ rows. For a tight endpoint of gain
$a$, Lemma~\ref{lem:tightspan} supplies a completion using the old
singletons. The equality case applies to its entire difference from
the starting basis, with $T$ added just once. The previous intermediate
supports need not be contained in this difference.

\section{The information a shell passes to its parent}\label{sec:expose}

For a shell $H$, let $E(H)$ be its input pairs and $E_0(H)$ the
ones outside its children. Put $D=D_H=2h+1$ and $p=p_H$. Let
$A_H$ agree with $\widehat K$ at entries $xy$ with $H(x,y)=H$
and $f_x+f_y=D$, and be zero elsewhere. Use the same convention
at $R$. Write $A_H[u,v]=u^\top A_Hv$ and identify a position with
its coordinate vector.

\subsection{Signed contraction and masked tests}

Fix $Q\subseteq E(H)$, and take in $H$ all endpoints of $Q$ and
all of $T\cap H$. Order these $2b+1$ positions $x_1,\ldots,x_{2b+1}$
with each descendant contiguous. To leave $x_i$ exposed, pair all
other positions by tight contacts, counting a fictitious edge from
$x_i$ to the exterior. Require one crossing at every proper descendant.
Write $\mathcal M_i$ for the resulting matchings of the other
positions, with $\operatorname{sgn}(M)$ the Pfaffian sign in their
induced order. Before projection the cofactor has entries
\[
 \widetilde w_{x_i}=(-1)^{i-1}\!
 \sum_{M\in\mathcal M_i}\operatorname{sgn}(M)
 \prod_{\substack{\{x_j,x_l\}\in M\\ j<l}}
 \widehat K_{x_j x_l}.
\]
Set unselected coordinates to zero. Finally hide each auxiliary tip whose bud also
lies in $H$, by setting its \emph{output} coordinate to zero. Denote
this projected cofactor by $w_H(Q)$.

To see the substitution rule, expand a matching on the chosen
positions. Each child $K$ has odd size and exactly one endpoint
used in an edge to the exterior of $K$, possibly the fictitious
edge. Move this endpoint to the end of the child block. If it
was in position $i$ there, the sign is $(-1)^{i-1}$, since the
block has odd length. Its even remainder moves past all other
positions with sign $+1$. Summing the internal matchings now
replaces the child by its cofactor vector. The exterior edge
contributes the pairing $A_H[u,v]$ of the two corresponding
vectors, or its pairing with the final test position. Conversely
these choices reconstruct exactly the original matchings. This
proves the substitution rule up to a common ordering sign,
including over fields of characteristic two. A hidden tip can
never be the endpoint used outside its block because its bud
is internal. Its internal edges must still be kept in the sum.

Concretely, the contracted positions are the two endpoints of
each chosen direct pair, the vector of each child $K$ with a
distinct bud together with $b_K$, and one starting position.
This last position is the vector of the inheriting child if
one exists and $t_H$ otherwise. A child vector here means
$w_K(Q\cap E(K))$, embedded by zero extension. At $R$ the
selected singleton rows replace the starting position. The resulting
Pfaffian is the full matching sum whenever the selected support
satisfies $L=a\ell$, by Lemma~\ref{lem:one-crossing}.

For $Q=\varnothing$, induction gives a nonzero multiple of $t_H$.
Indeed every noninheriting empty child supplies only its tip
as a possible coordinate. At the parent this tip is hidden from
the output and can match only its bud, by the preceding protection
property. Their entry survives in $A_H$ because it is nonzero,
their first common node is $H$ and their level sum is $D_H$.
Remove this forced pair of positions, retaining its nonzero scalar
factor. This leaves the starting position, a nonzero multiple of
$t_H$. The same removal applies to any empty noninheriting child
of a nonempty selection.

\begin{lemma}[Exposure level and side]\label{lem:hi-grade}
In every contributing matching, the exposed position has level
$\mu_H(Q)=p+|Q|$. Its side is determined by $H$ and $|Q|$.
In particular $w_H(Q)=0$ if $\mu_H(Q)>D-p$.
\end{lemma}
\begin{proof}
Work term by term, before summing any coefficients. Give a
position of level $i$ value $i-D/2$. In the contracted
table contacts have value sum zero. In the empty selection the total
is $p-D/2$. Each direct input pair adds one, and a child $K$ changes
the total by $\mu_K-p_K$ by induction, including an inherited start.
The exposed position carries the total. For the side, count rows
minus columns in the original region. At $Q=\varnothing$ the
difference is the sign $\sigma_H\in\{1,-1\}$ of the split tip. Each
input pair adds $2$ or $-2$. A surviving term has difference $\pm1$,
uniquely determined by $\sigma_H+2|Q|$ modulo four.
\end{proof}

These rules give an ordinary determinant test even for a singular
proposal. Fix $Q$ and a test vector $z$. Add a final test position
outside $H$ with entries $z_x$ from selected visible coordinates
$x$, keeping every internal position whether visible or hidden.
Among original contacts keep only tight ones. For each shell
$K\subseteq H$, including $H$, compute the number of rows minus
the number of columns on the chosen positions in $K$. If its
absolute value differs from one or the prescribed level lies
outside the range of $K$, return zero. Otherwise retain a crossing
entry only if its endpoint in $K$ is on the excess side and has
level $p_K+|Q\cap E(K)|$. Apply all these restrictions simultaneously,
including to the test edge. Place the test position on the side
opposite the excess of $H$.

In a perfect matching of the masked matrix every crossing at $K$
has the same orientation. Internal contacts cancel in the row
excess, so exactly one crossing remains. Conversely, any term in
the cofactor expansion against $z$ satisfies all masks by applying
Lemma~\ref{lem:hi-grade} to each nested region. Expanding at the
last position gives $z^\top w_H(Q)$, up to a common ordering sign.
Grouping the two sides now turns the Pfaffian into a square
determinant up to sign, with the same normalization for all $z$.
Local visibility and visibility at the maximal containing shell
can differ only at the split tip of $H$. For positive $|Q|$ this
tip fails the level test. An empty state retains its local tip
until its forced edge is used.

\subsection{Folding the levels}

For $1\le i\le D$ put $F_D(i)=\min(i,D+1-i)$ and let
$F_D(a,b]$ denote the multiset of these values for $a<i\le b$.
Both ends of a direct pair $e$ have the same folded value $j_e$.
Write $\mu_K=\mu_K(Q\cap E(K))$ for each child.
Every contributing term satisfies
\begin{equation}\label{eq:fold}
 \biguplus_{e\in Q\cap E_0(H)}\{j_e\}
 \ \uplus\ \biguplus_{K\text{ child of }H} F_D(p_K,\mu_K]
 = F_D(p,\mu_H(Q)] .
\end{equation}
All the folds on the left use the \emph{parent's} time. To prove
this, repeat the level count with the rational vector
\[
 u(i)=\sum_{j=1}^i {\bf e}_{F_D(j)}
       -\tfrac12\sum_{j=1}^D {\bf e}_{F_D(j)}.
\]
Reflection of the index interval gives $u(i)+u(D-i)=0$ for
$0\le i\le D$ and $u(i)+u(D+1-i)={\bf e}_{F_D(i)}$ for $1\le i\le D$.
Thus each contracted contact contributes zero. A direct input pair
contributes its folded unit vector and the change at a child is
$u(\mu_K)-u(p_K)$, including for the starting child. Equating their
sum to $u(\mu_H(Q))-u(p)$ proves \eqref{eq:fold}.

At $R$ take $D=\ell$ and $2a$ singleton rows. A complete matching
leaves no exposure, while the singleton rows contribute $2a u(0)$.
Thus the right side at $R$ is $a$ copies of $F_\ell(0,\ell]$.
These multiset identities can be subtracted for two contributing
profiles if direct pairs are retained and each child height is
nondecreasing. A child then contributes only the interval of new
levels, regardless of which input pairs are retained inside it.

\begin{lemma}[Two coordinates suffice]\label{lem:two-coordinates}
Every $w_H(Q)$ has at most two nonzero coordinates.
\end{lemma}
\begin{proof}
The assertion holds for the empty selection. Assume $w_H(Q)\ne0$
and put $f=\mu_H(Q)>p$. There is a contributing matching, so
\eqref{eq:fold} holds. Every nonempty child $K$ has $\mu_K\le f$.
Indeed, if $\mu_K\le h+1$, its last folded value is $\mu_K$ and
is first available at that level. If $\mu_K>h+1$, put
$j=D+1-\mu_K$. We have $j>p_K$ because $\mu_K\le D_K-p_K$ and
$D_K\le D-2$. The child interval uses $j$ twice, forcing the
right side to reach the second occurrence at $\mu_K$.

Consider all possible exposed positions in the contracted table.
An unchanged start has level $p$ and empty noninheriting children
have been removed. By the level lemma the only candidates are
\begin{enumerate}
\item a nonempty child vector with $\mu_K=f$, including an
inherited start,
\item a direct input endpoint at level $f$,
\item the bud of a nonempty child with $D-p_K=f$.
\end{enumerate}
Let $j=F_D(f)$. Every candidate requires a contribution of $j$
on the left of \eqref{eq:fold}. For a bud this is the first step
of its child, since $F_D(p_K+1)=j$. A child of the first kind
uses the entire multiplicity of $j$, once if $f\le h+1$ and twice
otherwise, as just shown. Its own bud, if present, cannot have
level $f$, since $D-p_K>D_K-p_K\ge f$. No other candidate remains.
Expanding the contracted cofactor at this single position shows
that $w_H(Q)$ is a scalar multiple of the embedded child vector.
No output coordinate of this vector is hidden at the parent,
since $f>p_K$ excludes its tip. Induction gives the bound.

In the remaining cases distinct contributing children and direct
pairs use separate occurrences of $j$, of which there are at most
two. A direct pair can supply two level-$f$ endpoints only at
$f=h+1$. Then $j$ has multiplicity one, so this pair alone
supplies the candidates.
\end{proof}

For example, take $D=7$ and $p=1$. The consecutive folded values
available are $2,3,4,3,2$. A child with $p_K=2$ and
$D_K=5$ can advance only to level $3$. This uses a folded $3$ and
makes its bud at level $5$ a candidate. A child ending at $5$
would require $p_K=0$ and $D_K=5$,
which violates $p_K\ge p$ and uses the absent value $1$. Thus any
exposure at $5$ here is supported on direct endpoints or buds.
When both coefficients occur we must keep their relative sign.
For instance over an odd-characteristic field the functional
$(1,-1)$ vanishes on $(1,1)$ but not on $(1,-1)$.

\paragraph{Static spaces.}
The space needed at each level is
\begin{equation}\label{eq:publish}
 W_H(f)=\operatorname{span}_{F}
 \{w_H(Q): Q\subseteq E(H),\ p+|Q|=f\}.
\end{equation}
Each space is fixed at the hit. The proof of contraction is
multilinear in the child vectors, since exactly one position of
each child is used. Consequently, for a nonzero exterior test,
one can replace each growing child in turn by a representative
from any spanning family of actual exposures at its new height.
Holding all other arguments fixed gives a linear functional that
is nonzero on at least one member. Children with unchanged support
can simply be held fixed. At the root the same argument applies to
the maximal shells. This explains why the computation can use a
static family while allowing a growing group to replace its whole
support. Computing small spanning families and recovering their
witnesses without enumerating $Q$ is the next task.

\section{Computing all shell bases in one pass}\label{sec:shell}

A phase may replace the support already chosen inside a maximal shell.
The exterior needs its size and its current exposure vector. We tabulate
a basis of each space $W_H(f)$ from~\eqref{eq:publish} once, processing
children before parents. Every stored direction comes with a specific
support $Q$ and is a nonzero scalar multiple of $w_H(Q)$. This enables
us to decode a successful test even after many replacements.

A single choice in a child can represent many input pairs, whereas we
want to extend a minor one pair at a time. We first expand the choice
into unit steps. The number of ways to combine these steps can be
exponential. Complementary levels reduce every successful test to blocks
of order at most two. A forest then suffices to represent the
two-position choices without constructing the full graph.

\subsection{Representing a change of size by unit steps}

Fix $H$ with $D=D_H=2h+1$ and $p=p_H$. Write $E_b(H)$ for the input pairs
of $E(H)$ on side $b$ of the initial dictionary of the phase, and
$\eta_b(H)=\mathbf 1_{\{t_H\text{ on side }b\}}$. Set
\[
 L_H=\min\bigl\{|E(H)|,\,D-2p,\,
                 \min_b(2|E_b(H)|+\eta_b(H))\bigr\}.
\]
Only offsets $1\le i\le L_H$ need to be computed. Indeed, a nonzero
exposure at $f=p+i$ requires $f\le D-p$ and
\begin{equation}\label{eq:shell-count}
 2|Q\cap E_b(H)|+\eta_b(H)=i+\mathbf 1_{\{\text{exit on side }b\}}.
\end{equation}
Each internal contact uses one position on each side, and every complete
auxiliary pair supplies one of each. Offset zero has the known tip direction.

Construct a fixed list of \emph{records}. Each record $a$ has two
positions $a^-,a^+$ called mates, interchanged by $x\mapsto\bar x$.
Write $f_{a^-}=D-\tau_a$ and $f_{a^+}=\tau_a+1$, so the levels
sum to $D+1$. Each position $x$ carries a numerical vector
$v_x$ in the frozen coordinates, possibly zero. There is also a starting
position $o$ of level $p$ with $v_o$ the unit vector at $t_H$.
\begin{enumerate}
\item Each direct pair in $E_0(H)$ contributes one record. Order its
      positions arbitrarily and use their original levels and unit vectors.
\item For each child $K$, let $d_K$ be its largest positive offset with
      a nonempty basis, or zero if none exists. At step $i=1,\ldots,d_K$
      use levels
      \[
          f_{a^-}=D-p_K-i+1,\qquad f_{a^+}=p_K+i.
      \]
      Make a record for each stored direction at $p_K+i$, putting
      this vector at the exit $a^+$. At an empty intermediate step
      make one record with $v_{a^+}=0$.
\item At step one put the unit vector at $b_K$ on the entrance $a^-$.
      If $K$ inherits the tip of $H$, replace this by a zero vector
      with a private unit contact to $o$. At every step $i>1$ the
      entrance has zero vector and private unit contacts to \emph{all}
      exits of step $i-1$ of $K$.
\end{enumerate}
Both positions of a child record have the side of its exit, alternating
from the side opposite $t_K$ at step one by Lemma~\ref{lem:hi-grade}.
Use the same rule for gaps. All record levels are in $[p+1,D-p]$,
by the level bounds in $H$ and $K$ and the mate sums.

Let $M_{xy}=A_H[v_x,v_y]$ except for the private entries, where
$M_{a^-,x}=1$ from the entrance to its designated partners and
$M_{x,a^-}=-1$. All copies of a given entrance have identical rows.
Every nonzero entry joins complementary levels, summing to $D$.
For a linear test $z$ at $f>p$, append a position $*$ at $D-f$ with
$M_{x*}=z^\top v_x$ at level $f$ and zero elsewhere, extending by
alternation. The test uses the projected coordinates of $H$. In
particular a private entrance or a gap exit has zero test entry.
Call the test successful on a list of distinct records if the principal
submatrix on these whole records and $o,*$ is nonsingular.

\begin{lemma}[Prefix expansion]\label{lem:shell-prefix}
Every successful list has $f-p$ records. In each child it uses
one record at every step of a prefix, possibly empty, and the last
exit of a nonempty prefix is genuine. Decode any such list by taking
the direct pairs and, in each used child, \emph{only} the support of
its last exit. The decoded set $Q$ has size $f-p$, and success is
equivalent to $z^\top w_H(Q)\ne 0$. Every test nonzero on $W_H(f)$
succeeds on some such list.
\end{lemma}
\begin{proof}
For $j$ records a nonzero matching term gives
$j(D+1)+p+(D-f)=(j+1)D$ by summing the levels. Repeated entrances at
a step give equal rows. A missing predecessor at step $i>1$ gives a
zero row. A last zero exit would have no successor and hence also a
zero row. Disjointness of child blocks and direct pairs now gives the
size assertion.

Expand the Pfaffian along private entrances in decreasing step order.
Each forces the preceding exit (Figure~\ref{fig:records}).
An inherited first entrance removes $o$. An unused ordinary child and
its bud were suppressed in advance by their forced tip--bud entry.
An unused inheriting child is represented by $o$. The remaining
Pfaffian is exactly the contracted test of Section~\ref{sec:expose}
up to a nonzero scalar independent of $z$. This proves the equivalence
even if the contracted test vanishes.

Finally, if $z$ is nonzero on the span, choose a support it detects.
With the other children fixed the contracted Pfaffian is linear
in the direction of each used child. Replace these directions one
at a time by basis members at their respective offsets, preserving
success. Fill earlier steps arbitrarily, including the prescribed
zero records at gaps. The forced expansions prove success of this list.
\end{proof}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \i/\x in {1/0,2/4.35,3/8.7}{
   \draw[fill=shade,draw=ink,rounded corners=3pt] (\x,-.46) rectangle ++(2.7,.92);
   \node at (\x+.57,0) {$a_{\i}^-$};
   \node at (\x+2.13,0) {$a_{\i}^+$};
   \draw[ink,densely dashed] (\x+.94,0)--(\x+1.76,0);
   \node[font=\small] at (\x+1.35,.78) {$p_K+\i$};
 }
 \foreach \x in {2.7,7.05}{
   \draw[very thick,sea] (\x,0)--++(1.65,0);
   \node[above,text=sea] at (\x+.825,0) {$1$};
 }
 \draw[ink,thick] (-.75,0)--(0,0);
 \draw[ink,thick] (11.4,0)--(12.15,0);
 \node[below,font=\small] at (.57,-.53) {$b_K$};
 \node[below,font=\small] at (10.83,-.53) {$w_K(Q_3)$};
\end{tikzpicture}
\caption{A noninheriting child $K$ used to depth three. Boxes are
selected records and dashed lines indicate mates. Solid unit entries
force the matches $a_2^-a_1^+$ and $a_3^-a_2^+$ in this restriction.
Only the two outside positions survive the expansion. The last exit
represents a nonzero multiple of $w_K(Q_3)$ with $|Q_3|=3$.
No containment of the earlier supports in $Q_3$ is required.}
\label{fig:records}
\end{figure}

\subsection{Two sweeps through the levels}

We first describe the full recurrence, excluding $*$ from both
sweeps. Only levels $p<f\le p+L_H$ need final answers. Start with
$R_p=\{o\}$ and, for $p\le b<h$, compute
\[
 R_{b+1}=\{x:f_x=b+1,\ M_{u,\bar x}\ne0\text{ for some }u\in R_b\}.
\]
Keep one predecessor for each reached position. For $p<f\le h$ the
candidates are $v_u$ for $u\in R_f$.

For $h+1\le f\le D-p$ define a graph $G_f$ on the positions of level
$f$. The edges of $G_{h+1}$ are exactly the records with both mates
at $h+1$, called central records. For $h+1\le f<D-p$, set
\begin{equation}\label{eq:shell-transfer}
\begin{aligned}
 B_{ix}&=M_{\bar i,x}
 &&(f_i=f+1,\ f_x=f),\\
 ij\in G_{f+1}&\ \Longleftrightarrow\
 \exists xy\in G_f:\ \det B[i,j\,;\,x,y]\ne0.
\end{aligned}
\end{equation}
Here the two row indices precede the two column indices in a minor.
The high-level candidates, including the central case, are
\begin{equation}\label{eq:shell-ray}
  M_{ux}v_y-M_{uy}v_x,\qquad u\in R_{D-f},\quad xy\in G_f .
\end{equation}
Both coefficients use \emph{the same} reached position. A witness for an edge is
the central record or a preceding edge giving its nonzero minor.
We will store these links only on a sparse subset of edges.

\begin{lemma}[Correctness of the sweeps]\label{lem:shell-sweeps}
For $p<f\le D-p$ the full set of candidates at level $f$ spans
$W_H(f)$. Every nonzero candidate is proportional to $w_H(Q)$ for
a support $Q$ recovered from its forward and edge witnesses.
\end{lemma}
\begin{proof}
Group the test matrix of a successful list by complementary levels.
Since $D$ is odd it is a direct sum of alternating blocks
$\left(\begin{smallmatrix}0&B'\\-{B'}^\top&0\end{smallmatrix}\right)$.
Success requires every $B'$ to be square and nonsingular.
Let $c_b$ count positions at level $b$ for $0\le b\le h$, hence also
at $D-b$. The mates of the record positions at $b$ are exactly the
record positions at $D+1-b$. Accounting for the unpaired positions
$o,*$ at $p,D-f$ gives, with $c_{-1}=0$,
\[
 c_b-c_{b-1}=\mathbf 1_{\{b=p\}}+\mathbf 1_{\{b=D-f\}}
                   -\mathbf 1_{\{b=f+1\}} .
\]
For $f\le h$ there is one row at each level $p,\ldots,f$ and none
elsewhere on the lower half. Successive scalar blocks give a forward
path, ending with the test $z^\top v_u$.

For $f>h$ there is one row from $p$ up to but excluding $D-f$, then
two through $h$. The two upper positions at $h+1$ must be mates.
Starting there and moving outwards, each two-row block above $D-f$
has columns $x,y$ and rows $\bar i,\bar j$, yielding exactly the
minor in~\eqref{eq:shell-transfer}. At $D-f$ the rows are a reached
position $u$ and $*$. This determinant, up to sign, is the test on
\eqref{eq:shell-ray}. Thus every successful test detects a candidate.

Conversely follow the forward links and, in the high case, the
witnesses of the edge back to the center. The records are distinct.
In the high case their lower mate levels are $p+1,\ldots,D-f$ on the
forward path, then $D-f+1,\ldots,h$ with two different records at
each level in the edge witnesses, followed by the central record.
This gives $(D-f-p)+2(f-h-1)+1=f-p$ records. In the low case the
forward path alone contributes $f-p$ records. The resulting blocks
are nonsingular whenever the test detects the candidate.

Fix a nonzero candidate and its links. Some test detects it, so the
list decodes by Lemma~\ref{lem:shell-prefix}. The same list works
for every test detecting that candidate. Thus every functional
vanishing on the decoded exposure vanishes on the candidate, which
is a nonzero multiple of that exposure. The first implication gives
spanning by separation in finite dimension.
\end{proof}

\subsection{Retaining enough edges}

The graphs in~\eqref{eq:shell-transfer} can be dense. Write
$a_x=(M_{ux})_{u\in R_{D-f}}$ and call $x$ live if $a_x\ne0$.
Retain a spanning forest on the live induced graph and, for each other
vertex having a live neighbor, one edge to such a neighbor.
For a linear functional $z$, put $z_x=z^\top v_x$.
Annihilating all the directions amounts to
\begin{equation}\label{eq:shell-balance}
                    a_x z_y=a_y z_x \qquad(xy\in G_f).
\end{equation}
On a live path, a zero $z_x$ propagates through the path. Otherwise
$a_x/z_x$ is constant. In either case the endpoint equation follows.
For a nonlive vertex $x$ with a live neighbor the equations require
precisely $z_x=0$. Two nonlive endpoints impose no constraint.
The retained edges thus suffice for the current answer.

\begin{lemma}[Propagation of the forest]\label{lem:shell-forest}
Using just the retained edges on the right of~\eqref{eq:shell-transfer}
preserves the live components and all incidences of nonlive vertices
with the live set, in the sense of existence of a live neighbor.
\end{lemma}
\begin{proof}
Restrict $B$ to rows live at $f+1$. A row $i$ belongs to this
restriction exactly when $\bar i\in R_{D-f}$, by the recurrence
from $D-f-1$ to $D-f>p$. All reached positions at $D-f$ have mates.
The nonzero columns of the restriction are therefore precisely the
live vertices at $f$. Only live--live column edges can give a
live--live row edge.

Consider a connected component of the live column graph. If its columns
have rank one there is no live row edge from this component. Otherwise some
tree edge joins independent columns. The rows supported on those two
columns become connected, since two independent pivot rows are adjacent
and each nonzero row on the two columns is adjacent to one of them.
An adjacent pair of proportional columns has equal supports. Traversing
the tree thus connects all rows supported anywhere in the component.

For an additional, nonlive row $u$, failure to make a minor with any
live row on a tree edge $xy$ says $u_x B_{\cdot y}=u_y B_{\cdot x}$
on the live rows. On live columns this propagates along the tree.
On an edge from a zero column $x$ to a live column it says $u_x=0$,
independently of the neighbor. Two zero columns never yield a hit.
These are exactly the required tests.
\end{proof}

Starting with the central records, we can therefore thin after
every transfer. Each retained edge is a true edge with a witness,
and the resulting graph at each level has the same live components
and the same nonlive vertices adjacent to them as the full graph.
Here only existence of a live neighbor is asserted for each such
vertex.

\paragraph{Computing the transfer sparsely.}
Orient the retained trees toward live roots, with nonlive vertices as
leaves. For now count each position separately. Store the distinct
live rows with nonzero entry in column $x$ of $B$ as a list $D_x$.
On each edge from child $x$ to parent $y$ with $D_x\ne\varnothing$,
test the first row of $D_x$ against all rows in
\[
                  D_x\quad\text{and the first } |D_x|+1
                        \text{ entries of }D_y .
\]
Here a test computes the two-row minor in columns $x,y$. If any
entries of $D_y$ are omitted, the prefix already contains a row
outside $D_x$, giving a nonzero minor. Otherwise the scan tests a
nonzero row against all possibly nonzero rows, detecting rank two
exactly.

On finding two pivot rows emit their edge. For each of the two
columns, on its \emph{first} independent incidence, join every other
row of its support to a pivot using a nonzero minor. Each such row
has a partner since the pivots span the two-dimensional row space.
On a later independent incidence at least one new pivot belongs to
that already connected support. Thus the emitted edges connect
exactly the required live components. Store $xy$ as their witness.
Each column is a child at most once, and its full support needs
expansion at most once.

To find neighbors for nonlive rows, save for each retained column
edge at most two live rows spanning its two-column restriction.
Use the two pivots in rank two and the first available rows of the
two lists otherwise. Place a reference to this information at each
endpoint whose opposite endpoint is live. For a nonlive row $u$ scan
the references at its nonzeros, stopping at the first nonzero minor
against a saved row. Any nonzero minor has a nonzero product
$u_xB_{iy}$ or $u_yB_{ix}$ with $i$ live. Thus it is covered by a
reference and the spanning rows detect success. A failed reference
at $x$ has $u_x\ne0$ and must have $u_y\ne0$ as well, since $y$ is
live. The forest induced by the support of $u$ has at most the size
of that support in edges, each charged at most twice. The entire
transfer, including a traversal to thin its output again, is linear
in the numbers of positions, retained edges and nonzeros of $B$
with indexed entry access.

\paragraph{Shared entrances.}
To realize the bound without multiplying the number of contacts,
give all copies of one entrance a single address. Keep distinct
record indices for taking mates. All other positions have their own
addresses. In the forward sweep scan a reached address once with
one reached representative $u$. A nonzero contact to an address
marks it with this predecessor. Then visit the \emph{mates} $x$ of
the positions at each marked address, recording $u$ for them.
In particular reachability of $x$ is determined by the address of
$\bar x$, even when $x$ shares its own address with other positions.

For a transfer, project column vertices to their addresses. Copies
have identical columns, profiles $a_x$ and images $v_x$. A projected
loop yields zero minor and zero direction. Keep a physical witness
for each remaining edge used. Every live path projects to a live walk
after deleting loops, and an edge from a nonlive to a live vertex
keeps that property. Thus the projected edges still suffice by
Lemma~\ref{lem:shell-forest}, and can be thinned again. A minor
computed on addresses is valid for the particular edge witnessing
them.

Group eligible rows $i$ by the address of $\bar i$ and the live bit
of $i$. There are at most two classes per mate address. Transfer on
one representative per class, then restore physical rows before
projecting to the next column addresses. Rows in a class have zero
mutual minor and identical minors against all other rows. Give each
extra live copy an edge to a live neighbor of its representative if
one exists, reusing the same witness. Otherwise all these copies
are isolated in the live graph. For every extra nonlive copy retain
a witness to the representative's live neighbor whenever present.
This costs one additional edge per copy at most. Throughout, each
retained edge refers to actual record indices and to a single
witness at the preceding level.

\paragraph{Selecting an independent list.}
At a terminal level identify duplicate entrance addresses, keeping
one physical witness for each chosen edge. Call a position visible
when $v_x\ne0$, independently of whether it is live. The visible images
at distinct addresses are independent. Direct positions and ordinary
buds are separate axes, and each child supplies a basis on its own
coordinate set. At a low level take precisely the distinct visible
images reached. At a high level thin the projected graph and use
\eqref{eq:shell-balance} as follows. Each row chosen for an edge
contributes the corresponding vector in~\eqref{eq:shell-ray}.
\begin{enumerate}
\item Each visible nonlive vertex with a live neighbor contributes
      its own direction, using any row nonzero at that neighbor.
\item In a live tree with invisible vertices, mark all of them.
      They already satisfy $z_x=0$. In an entirely visible tree with
      an edge of independent profiles, take the two pivot rows of
      one such edge and mark its endpoints. These equations likewise
      force both values to zero. In either case propagate marks from
      a marked $x$ to an unmarked neighbor $y$ using a row nonzero
      at $x$, forcing $z_y=0$.
\item In an entirely visible tree with proportional profiles along
      every edge, choose a root. Traverse outwards, taking one row
      nonzero at the parent per tree edge. This imposes the full
      equation for the edge by proportionality. An isolated vertex
      requires no row.
\end{enumerate}
The chosen rows imply all the equations and therefore span the answer.
They are independent because each propagation or outward traversal
introduces a fresh visible coordinate with nonzero coefficient, and
a two-row start has a nonsingular pivot minor. The profile tests have
the same child-first scan bound as the transfer. Backtracking a chosen
row and its edge gives a genuine support by
Lemma~\ref{lem:shell-sweeps}. Even when an input image already has two
coordinates, the result after combining coefficients has at most two
by Lemma~\ref{lem:two-coordinates}.

\subsection{Width and total cost}

\begin{lemma}[Width on each side]\label{lem:shell-width}
For a shell $H$ and either side $b$, there are at most $5|E_b(H)|$
records on that side in the list offered to the parent, including
gap records. The same bound holds for the number of numerical
contact positions, counting the first entrance once.
\end{lemma}
\begin{proof}
At positive offsets an exposure coordinate is an input endpoint or an
internal bud. It determines its offset by its level. Independence at
each level therefore charges all genuine directions on side $b$ to
at most $2|E_b(H)|$ input endpoints and the distinct possible buds.

For any such bud, let $C$ be the highest shell separating it from its
tip and $U$ its parent, contained in $H$ or equal to it. Choose a nonzero
cofactor term exposing this bud in $H$. It also exposes the bud in
$U$, since the fictitious edge crosses $U$. The child $C$ must be
used, since otherwise its tip would force the bud. Let $i_C,i_U$
count the input pairs used in the respective shells in this term.
The exit of $U$ is the bud at level $D_U-p_C$. By the level count
and $p_U\le p_C$, $D_U\ge D_C+2$,
\[
  i_U=D_U-p_C-p_U\ \ge\ D_C+2-2p_C\ \ge\ i_C+2 .
\]
The child tip is opposite $b$ and the parent exit is on $b$.
By~\eqref{eq:shell-count} at least one and at most $(i_C+1)/2$
pairs on side $b$ occur in $C$, while at least $i_U/2$ occur in $U$.
In particular some selected pair on $b$ in $U$ lies outside $C$,
so $\varnothing\ne E_b(C)\subsetneq E_b(U)$. Different buds give
distinct nonempty sets $E_b(C)$, since on a nested pair the smaller
set is already strictly smaller at its parent. They are laminar, so
there are at most $2|E_b(H)|$ of them (adjoin the singletons and count
branching nodes). Finally the steps alternate sides beginning opposite
the tip. Applying~\eqref{eq:shell-count} to a witness at the last
nonempty step bounds the number of steps on $b$ by $|E_b(H)|$.
Indeed the number of steps on $b$ equals the number of selected
pairs on $b$ in that witness. This pays for all gaps in the record
count, or for the first entrance in the contact count.
\end{proof}

For each shell partition $E(H)$ into one-element blocks for direct
pairs and one block per child. Write $c_H=|E(H)|$ and let $a_H$ count
unordered numerical contact candidates across distinct blocks on
opposite sides, using one address per entrance. Within a child,
two exits give zero in $A_H$ and a positive exit is never complementary
to its own bud. A direct pair lies on one side. Thus only contacts at
$o$ and private links remain, with $O(1+c_H)$ descriptors since each
exit links to at most one next entrance address.

By Lemma~\ref{lem:shell-width} a block containing $q$ pairs on a
given side contributes at most $5q$ numerical addresses on that side,
also for a direct block. Consequently
\[
 \sum_H a_H\le25|J|(m-|J|),\qquad
 \sum_H c_H\le mk .
\]
Indeed an opposite-side pair of input identifiers is charged only at
its least common ancestor. An input identifier lies in at most $k$
positive shells by strict decrease of the cut times. To enumerate
contacts, visit the nonempty address lists of the two sides by block.
Skip a block paired with itself in constant time. Every other visit
outputs at least one candidate. Computing a coefficient uses at most
four physical entries by Lemma~\ref{lem:two-coordinates}.

Bucket both orientations by level, preserving indexed access to
entries and lists of nonzeros. Each contact participates at a bounded
number of levels in the forward sweep, transfers and terminal scans.
For profiles, identical reached addresses need only one reached row
representative. For transfers, the two possible row classes per
address likewise introduce a constant factor. Per level the remaining
work for flags, representatives and forest traversals is $O(1+c_H)$.
There are $O(1+c_H)$ output directions over all levels by the same
width bound. To recover one, follow its links and mark the last step
in each child encountered. Copy only the supports of those last steps
and the direct pairs, clearing the marks on the visited children.
The list and decoded support have the same size, so this costs
$O(1+L_H)$ per direction.

The membership lists have total size $O(mk)$ by the depth bound,
and all child lists together cost $O(m)$ since there are $O(m)$
shells. Thus the work in the short regime is
\[
 O\left(\sum_H \bigl(a_H+(k+1)(1+c_H)\bigr)+mk\right)=O(mr),
\]
using $|J|\le r/2$, $D_H<2k+1$ and $k^2\le r$.

In the costed program the sweeps and the final scans in \code{serveM}
share a numerical directory. With sufficient buffer space, preparing
it for $u$ listed arcs costs at most $18+4900u$ units. Each probe
returns the specified entry at cost at most $686$ by
\code{Panel.materialize\_spec} and \code{Panel.probe\_le}.
The cost is included by \code{Panel.schedule}. The assembled bound
in \code{UnitWall.stock\_spec} is $3\cdot10^{12}mr$ for all shell
tables in a short phase with $k\ge2$.

\subsection{The fixed table at the root}

Apply the record construction to the maximal shells and direct pairs
at $R$, now with $D=\ell$. Replace $o,*$ by the available singleton
positions of level zero. There is no inherited entrance. The table
has at most $5m$ records, at most $5|J|\le5r/2$ on the basic side.
Begin with the empty principal minor. An extension appends two unused
singleton positions and $\ell$ unused whole records, requiring the
enlarged minor to be nonsingular.

\begin{lemma}[Replacement at the root]\label{lem:refresh}
After $t$ successful extensions, let $P$ be the decoded set of
input pairs and $\Sigma\subseteq S$ the selected singleton positions.
Then $|P|=t\ell$, $|\Sigma|=2t$, and
\[
                  V(J\triangle P)\ \sqcup\ (S\setminus\Sigma)
\]
is a basis with $t$ more pairs than at phase entry. If no extension
exists, no augmentation of length $\ell$ remains at $J\triangle P$.
\end{lemma}
\begin{proof}
The repeated-row and forced-entry arguments of
Lemma~\ref{lem:shell-prefix} still apply with the singleton positions
in place of $o,*$. Thus the used maximal shells contribute prefixes
with genuine terminal exits, and the decoded size equals the number
$t\ell$ of records. The singleton count is $2t$ by construction.

On the original support consisting of $V(P)$ and $\Sigma$, with $T$
added, Lemma~\ref{lem:one-crossing} makes every nonzero term tight
with one crossing per shell. Hence the contracted Pfaffian, up to
nonzero factors, is the full Pfaffian on this support. The expanded
record minor after removing forced entries uses exactly that
contraction, with a nonzero rescaling of each terminal vector. Its
nonsingularity therefore proves the stated basis exchange by the
Schur complement on $T$. Counting columns gives
$2|J\triangle P|+|S|-2t=r$, so $J\triangle P$ is tight from $J$.

Conversely suppose a length-$\ell$ augmentation from $J\triangle P$
leads to $U$. By Lemma~\ref{lem:residual}, $U$ is tight from $J$ and
$J\triangle U$ adds $\ell$ new pairs to $P$. By
Lemma~\ref{lem:tightspan} applied to the current completion, $V(U)$
can be completed from $S\setminus\Sigma$, omitting exactly two more
singletons. The enlarged support therefore has a nonzero contracted
Pfaffian. Retain every unchanged block. For each growing maximal
shell choose a stored exposure at its new size preserving success,
one shell at a time by multilinearity. Keep the old prefix and append
the missing steps ending in this new record. Forced expansion removes
the old terminal exit. Together with the new direct records and the
two new singleton positions, this gives the required extension.
\end{proof}

The nested objects in this search are the record sets. The actual
supports need not be nested. Only the last decoded exchange is applied
to the ordinary dictionary.

\section{A single sweep of the root table}\label{sec:root}

Fix a short length $\ell=2k+1$, $k\ge 2$, with $\ell^2<r$. At the root we test
extensions of a growing minor of a \emph{fixed} alternating matrix
$M$. A successful test changes many numerical coefficients. Two
facts make a single sweep possible. Dependence of a pair of
directions survives an update, and the order of the pivot rows
preserves the zero prefixes already scanned in each column.

\subsection{From records to rectangular matrices}

Use the records of Section~\ref{sec:shell}, including the placeholder
at a missing intermediate step. Write $g$ for the level of a slot
and put $\tau_a=g(a^+)-1$ for a record $a$. Its slots have levels
\[
     g(a^-)=\ell-\tau_a,\qquad g(a^+)=\tau_a+1.
\]
They have the same side bit $b$, with $1$ denoting the basic side.
Direct records keep the bit of their pair. For a child block with
tip bit $\eta$, a record at zero-based
offset $u$ (step $u+1$) has bit $1$ precisely when $u\bmod 2=\eta$.
Indeed the first entrance has the bud's side, opposite the tip,
and the side alternates with the step by~\eqref{eq:shell-count}.
Use this convention also at a gap.
The singleton slots have level $0$ and bit $1$. Each nonzero entry
of $M$ joins complementary levels (sum $\ell$) and opposite bits.
This holds for the links between consecutive records as well as for
the exterior contacts. Both properties persist under taking the
Schur complement of a nonsingular principal submatrix. Indeed, after
grouping by level, only blocks from a level to its complement can be
nonzero. On a nonsingular restriction the paired blocks are square
and invertible, and inversion preserves this pattern. The same
argument applies to the side bits.

Keep records for which $g+b$ is odd on both slots. Contacts preserve
the parity of $g+b$, and the two slots of a record have the same
parity. An invertible restriction on whole records and singletons must
therefore be invertible on its even part. That part has no singletons.
If it had $v>0$ records, its total level would be $(\ell+1)v$.
Summing the $2v$ level equalities in a nonzero determinant term
counts each slot twice and gives total level $\ell v$, a contradiction. This proves
that discarding the even part loses no extension, also after earlier
successes.

Define the depth of a record to be the smaller of its two levels.
Form ordered lists $B_0,\ldots,B_{k+1}$ as follows.
\begin{itemize}
\item $B_0$ lists the singleton sources $S$ at phase entry. Removing
a source later clears a bit and leaves its position in the list.
\item For $1\le i\le k$, $B_i$ has one position per retained record
of depth $i$. Its lower slot is used as a row at level $i$ and its
upper slot as a column at level $\ell+1-i$.
\item $B_{k+1}$ has two consecutive positions for the two slots of
each central record, both of level $k+1$. They form one query.
\end{itemize}
List sources by singleton index. List the maximal shells by least
vertex identifier, followed by the direct pairs in index order.
Within a block order by offset and then by position in the stored
list. Preserve this order when distributing records by depth and
use the fixed slot order within a central pair.
For $0\le i\le k$, let $A_i$ have
rows $B_i$ and columns $B_{i+1}$. Read the entries of $M$ at the
indicated row and column slots, of levels $i$ and $\ell-i$.
Thus a position of $B_i$ for $1\le i\le k$ indexes a column
of $A_{i-1}$ and a row of $A_i$, representing the two different slots
of one record. After commitments use the residual entries in the
same positions.

\begin{lemma}\label{lem:stack-minors}
An extension by $\ell$ records and two unused sources with nonsingular
residual minor exists if and only if there are pairs $I_i$ of distinct
positions in $B_i$, with $I_0$ unused and $I_{k+1}$ a central query,
such that
\begin{equation}\label{eq:striptest}
          \det A_i[I_i,I_{i+1}]\ne0\qquad(0\le i\le k).
\end{equation}
Committing these pairs deletes the two sources and performs the
rank-two Schur update on every rectangle.
\end{lemma}
\begin{proof}
In a nonsingular restriction the level multiplicities $n_j$ satisfy
$n_j=n_{\ell-j}$. The record pairing also gives
$n_j=n_{\ell+1-j}$ for $1\le j\le\ell$. Hence
$n_j=n_{\ell-j}=n_{j+1}$ for $0\le j<\ell$.
Since $n_0=2$, every multiplicity is two. This forces two records at each depth $1,\ldots,k$
and one at depth $k+1$. Conversely, such a choice uses each of its
records in full. After permutation, each complementary pair of levels
contributes a block of the form
$\left(\begin{smallmatrix}0&D\\-D^{\mathsf T}&0\end{smallmatrix}\right)$,
where $D=A_i[I_i,I_{i+1}]$. Its determinant is $(\det D)^2$.
Eliminating this block changes only its own rectangle and its
transpose. The new rectangle is
\begin{equation}\label{eq:root-schur}
 A'_i=A_i-A_i[:,I_{i+1}]\,D^{-1}A_i[I_i,:].
\end{equation}
The restriction on the cumulative set stays nonsingular by the
Schur determinant identity. Rows and columns of previously used
slots are zero in the residual representation, so a repeated slot
cannot pass the test.
\end{proof}

By Lemma~\ref{lem:refresh}, a success in~\eqref{eq:striptest}
produces a tight endpoint with one more pair. Conversely, a length-$\ell$ augmentation
at the current endpoint supplies an enlarged minor by that lemma.
For each block whose size increases, the old records are kept, an
arbitrary allowed record fills each intervening step, and a basis
witness is chosen at the new last step. Forced expansion removes
the old exit even when its witness changes completely. Hence the
Schur complement tests precisely the added positions. The new
endpoint in original pair labels may be farther than $\ell$ from
its predecessor.

\subsection{Comparisons and permanent classes}

To analyze all comparisons at once, start with the vector space
$F^{B_0}$ and assign to source $u$ its coordinate vector if unused,
and zero otherwise. At step $i$ extend the current field by the
indeterminates $(X_{iu})_{u\in B_i}$. If $v_u$ are the vectors at
depth $i$, assign to the position of column $c$ of $A_i$ the vector
\[
                    V(c)=\sum_{u\in B_i} X_{iu} c_u v_u .
\]
All columns of the same panel use the \emph{same} indeterminates.
Use the same fields for every state of the sweep, recomputing the
vectors conceptually from the residual matrices. The program does
all its arithmetic in $F$.

Call a position live if its vector is nonzero. For any two columns
$c,d$, the coefficient of $X_{iu}X_{iv}$, $u<v$, in
$V(c)\wedge V(d)$ is $(c_ud_v-c_vd_u)v_u\wedge v_v$.
Consequently
\begin{align}
 V(c)\ne0
   &\iff \exists u\quad c_u\ne0,\quad v_u\ne0, \label{eq:root-live}\\
 V(c)\wedge V(d)\ne0
   &\iff \exists u,v\quad c_ud_v-c_vd_u\ne0,\quad
                      v_u\wedge v_v\ne0. \label{eq:root-ray}
\end{align}
Distinct unordered pairs have distinct monomials, also in
characteristic two. The same two indices chosen on the right of
\eqref{eq:root-ray} are the column indices in the next test down.
At the sources, independence means two distinct unused indices.
Thus a central query is independent exactly when it can be completed
to a sequence satisfying~\eqref{eq:striptest}.

\paragraph{Recursive comparison.}
Maintain an array of colors at each depth, initially the position
indices. Equal colors certify zero exterior product. To test a
central query first reject any dead endpoint or two equal colors.
For two live positions of distinct colors at any depth proceed as
follows.
\begin{enumerate}
\item At the sources return success with the two indices.
\item At depth $i+1$ copy the two columns of $A_i$ and list its live
rows in order, once. Apply Lemma~\ref{lem:cursor} to these rows
with the colors of $B_i$. If the rule has no candidate, return
failure.
\item Compare the proposed live rows of distinct colors recursively
at depth $i$. A success returns the current indices and the entire
answer from below. On failure, keep all changes at lower depths,
merge the colors of the two proposed rows in $B_i$, and repeat
step 2 on the saved columns and list.
\end{enumerate}
A comparison changes colors only at strictly lower depths. In
particular, the merge in step 3 is made by the caller. For a failed
comparison of two live central positions, the outer loop can assign
the first color to the second position in a single write, since the
central queries are disjoint.

For correctness, fix the numerical state. By induction, a failed
descent certifies proportionality of two \emph{nonzero} vectors.
Within each of their colors every other nonzero vector is therefore
on the same line. Zero vectors cause no difficulty since they never
serve as the two representatives being compared. The merge is valid
and strictly reduces the number of colors at this depth. If there
is no candidate, every nonzero two-row minor uses a dead row or
two rows of the same color, by Lemma~\ref{lem:cursor}. Equation
\eqref{eq:root-ray} then excludes independence. Conversely a
returned sequence witnesses independence by the same equation.

\paragraph{Implementing the retries.}
Keep the first nonzero row $\alpha$ and its first independent row
$\gamma$ fixed. Only the first nonzero row $\beta$ of color different
from $\alpha$ can change. Restart its scan \emph{at} the previous
hit, since earlier misses persist under merging. Every proposed
pair uses the current color of $\alpha$, including the case
$(\beta,\gamma)$, where $\gamma$ has that color.
Use a local bit array on the original colors of this call. Mark
the color of $\alpha$ initially and represent all marked colors
by a single name, initially this color. On failure read the
effective color of the first proposed row, mark the two original
colors and use the value read as the new common name. This gives
the merged colors in constant time per retry. On either return
materialize them by one pass through the rows.

\begin{lemma}\label{lem:root-survive}
After a success, at each level every live position was live before
the update and was independent of each of the two consumed positions
separately. Every pair independent after the update was independent
before it.
\end{lemma}
\begin{proof}
At the sources all three assertions follow from deletion. Assume
them for the input rows of one panel. Write $V$ and $V'$ for its
vector constructions with the old and the new row vectors, respectively. Let $e,f$ be the consumed rows
and $p,q$ the two selected columns. Write
$[c,d]_{uv}=c_ud_v-c_vd_u$. On row $u$ the update of any column is
\[
      c'_u=c_u-\lambda_u c_e-\mu_u c_f,\qquad
      (\lambda_u,\mu_u)=(p_u,q_u)
          \begin{pmatrix}p_e&q_e\\p_f&q_f\end{pmatrix}^{-1}.
\]
If $V(c)=0$, the three old entries $c_u,c_e,c_f$ vanish for any
surviving row $u$. Indeed $u$ was live by induction, and $e,f$
were live by selection. Equation~\eqref{eq:root-live} applied before
and after the update now gives $V'(c')=0$.

Suppose $V(c)$ and $V(d)$ were
dependent. For any rows $u,v$ independent after the update, the old rows
$u,v,e,f$ were pairwise independent in their formal directions.
Indeed $e,f$ passed the recursive test, and the other five comparisons
follow from the induction hypothesis. Thus all six numerical minors
of $c,d$ on these rows were zero by \eqref{eq:root-ray}.
Recombining the rows preserves rank at most one, so
$[c',d']_{uv}=0$. This holds for every pair of rows independent in
the updated state. Hence $V'(c')\wedge V'(d')=0$ by~\eqref{eq:root-ray}.

Finally suppose $V(c)$ was dependent with $V(p)$. For any surviving
row $u$, the same reasoning on $u,e,f$ gives rank at most one for
$c,p$. As $(p_e,p_f)\ne0$, the restriction of $c$ is a multiple of
$p$ there. The update kills $p$ and hence $c'_u=0$. Thus
$V'(c')=0$ by~\eqref{eq:root-live}. The same argument for $q$
proves the remaining assertion one level higher.
\end{proof}

Consequently all merges remain valid, including merges just made
on the successful descent. Every surviving row has a different
color from each pivot row immediately before the pivot. These are
the colors used when its panel chose the pivot rows, since the
final recursive call can change only lower levels. Thus the
zero-prefix conclusion of Lemma~\ref{lem:cursor} applies to
\eqref{eq:root-schur}.

\paragraph{Liveness and the outer loop.}
For each column store its first nonzero entry on a live row as
a row index, or store an end marker. By~\eqref{eq:root-live} this
index is present exactly when the corresponding position one level
up is live.
Compute the indices from the sources upward, both on entry and
after each commitment. On a refresh start at the previous stopping
row itself and advance past dead rows and zeros. Earlier dead rows
stay dead by Lemma~\ref{lem:root-survive}, and earlier zeros on
surviving rows remain zero by prefix preservation. An end marker
therefore remains valid forever.

Visit each central pair once. On a failed test keep the merges and
continue. On success save the returned indices, perform
\eqref{eq:root-schur} on all levels, clear the two source bits,
refresh the pointers, and continue with the next pair.
Lemma~\ref{lem:root-survive} rules out later success on any failed
pair. The two columns of a successful pair are zero after the update.
Thus the final residual admits no extension. By Lemmas~\ref{lem:stack-minors}
and~\ref{lem:refresh}, no length-$\ell$ gain remains. The decoded
endpoint is tight, so Lemma~\ref{lem:residual} excludes all shorter
gains as well.

\subsection{Cost of the sweep and reconstruction}

Put $w_i=|B_i|$ and let $t$ be the number of successes. Every success
uses two new positions in every list. In particular,
\[
                   2t\le w_i\quad(0\le i\le k+1),
                 \qquad 2t\le |S|\le r.
\]
By Lemma~\ref{lem:shell-width}, there are at most $5m$
records and at most $5|J|$ basic records. Including both slots and
the singleton positions gives at most $6r$ basic and $5N$ nonbasic
slots. For $0\le i\le k$ let $b_i,c_i$ count the basic and nonbasic
slots in the two levels $i,\ell-i$. The parity test puts rows and
columns on opposite sides, so $w_iw_{i+1}\le b_ic_i$ and
$w_{i+1}\le b_i+c_i$. The level pairs are disjoint. It follows that
\begin{equation}\label{eq:area-root}
 \sum_{i=0}^{k} w_i w_{i+1}\le 30Nr,\qquad
 2w_0+\sum_{i=0}^{k}2w_{i+1}(5w_i+1)\le324Nr .
\end{equation}
In the second inequality we used $w_0\le r$ and
$\sum_i w_{i+1}\le 6r+5N$. This includes the column overhead for
empty rectangles. Build the lists by scanning at most $\ell$ step
headers per block, emitting the record identifiers in order, then
using stable depth buckets. A private contact tests two block and
step identifiers. Each numerical contact uses at most two
coordinates from each incident vector, hence at most four entries
of the frozen table. Section~\ref{sec:phasecost} gives the
constant-time test for the level mask. Thus construction takes
$O(Nr)$ work.

\paragraph{Counting accesses.}
Consider a panel of size $a\times c$. In a single comparison the
column copies, live-row list and color passes cost $O(a+1)$
local visits. The $\beta$ scan advances at most $a$ times,
and at most $a$ failed descents are possible, each removing a
distinct color from the current partition. The other two scans
run just once. This gives $O(a+1)$ visits including all retries,
excluding the work done by the recursive calls.

There are at most $c$ failed comparisons called from above over
the entire sweep, since each causes a permanent merge among the
$c$ positions. At most $t$ comparisons succeed, since a success
propagates immediately to the top. At the top itself the disjoint
queries give at most $c/2$ calls altogether. This charges the work
separately at each level and gives $O(c(a+1))$ local visits.
The liveness pointers advance at most $ac$ times overall and stop
at most $(1+t)c$ times. Copying the two pivot rows and columns
costs $O((a+c)t)$ reads. Since $2t\le\min(a,c)$, all these
bounds sum to $O(Nr)$ by~\eqref{eq:area-root}. Initializing the
source array, returning the source answers and visiting the
$k+1$ panel headers on each refresh cost an additional
$O(r+(k+1)(1+t))=O(Nr)$.

\paragraph{Deferred updates.}
Read both pivot columns and rows of the current panel, including
earlier pending corrections, before changing it. Append the two
outer products from the factors
$-A_i[:,I_{i+1}]D^{-1}$ and $A_i[I_i,:]$ to the pending list.
Use the batches of sizes $1,2,\ldots$ in~\eqref{eq:triangular}.
An entry read adds the two scalar corrections for each pending
success. On filling a batch of size $b$, multiply the concatenated
factors, add the product to the stored panel, and clear that batch.
Since $b(b+1)/2\le t$, the inner dimension satisfies
\[
             (2b)^2\le 8t\le4\min(a,c,r).
\]
By Lemma~\ref{lem:rect} with size parameter $4r$, the product costs
$O_{F,\delta}(r^\delta ac)$, since $(a+c)(2b)^2\le8ac$.
There is no need to finish a partial batch. When $t=0$ there are
no products. Both the probe multiplier and the number of products
per panel are $O(\sqrt{1+t})$. The resulting sweep cost is
$O_{F,\delta}(Nr^{1+\delta}\sqrt{1+t})$.

\paragraph{Reading the result.}
Read the entrance slots of all saved paths, marking their block
and offset pairs in a bitmap. Keep an entrance exactly when the
next offset of its block is unmarked. Prefix expansion guarantees
that the retained record in each used block is genuine. Take the
union of the associated supports, toggle it in $J$ and read the
remaining singleton mask. There are $O((k+1)t)$ path positions.
Even allowing a descent of $k+1$ levels per position or source
read, copying $\ell$ identifiers per entrance and initializing
a bitmap indexed by registration round, representative and offset
(or direct pair index and offset), this costs
$O((k+1)^2(m+r+t))=O(Nr)$ since $\ell^2<r$.

\section{Implementing the search and bounding a phase}\label{sec:phasecost}

\subsection{Scanning and maintaining the forest}

We detail the costs behind $\mathcal S(\theta)$, including a miss.
Allocate names for the $N$ input endpoints, $r$ singleton positions
and $N+r+1$ auxiliary pairs. Thus $W=N+r+2(N+r+1)=O(m)$ names
suffice. Give the names consecutive integer identifiers.
Initially count each undiscovered endpoint as its own block.
Each discovery coalesces two previously undiscovered input
endpoints. Each ordinary blossom coalesces at least two old blocks
containing input endpoints. The number of blocks meeting the original
pair labels therefore decreases at every change, so there are at
most $N$ insertions.

\paragraph{Queue sizes.}
Let $E,O$ count all positions ever appended to even and odd lists
$V_i$, respectively. A pool initially contains the roots and input
endpoints, of which $2|J|+|S|=r$ are basic and $N-2|J|$ are nonbasic.
An insertion exchanges a pending entrance for a bud on the same
side. The new tip is excluded. Appended names are distinct, and
they all stay in the pool because only a still unscanned entrance
is exchanged out. Even levels are basic and odd ones nonbasic by
the search rules. Consequently $E\le r$ and $O\le N$.

Place the basic endpoints first. In an odd
\textsc{Grow} scan only a basic endpoint can qualify, so the first
$r$ positions suffice. Even scans may examine the entire input. An upper position and a lower position
in \textsc{Join} meet only in the round determined by the sum of their
levels. Indeed the larger level selects the outer list, and the
two levels of a tested pair are distinct since the sum is odd.
Thus there are at most
\[
                         EN+Or+EO\le 3Nr
\]
pair tests. The lists only grow, so their final sizes bound all
prefixes observed before an early return. The overhead per round,
including list guards and the snapshot below, is $O(W)$ since each
upper level occurs just once in that round. Growing a full queue
of size $u$ to $2u+1$ cells pays linear total initialization and
copying cost by the geometric sum. Since $\theta\le r$, the total
round overhead is $O(Nr)$.

\paragraph{Projected paths.}
Store a block directory, flags for discovery, labeling and retirement,
and the predecessor of each pending entrance. For each label store
its root, projected path of input endpoints and level. A discovery appends
$g\bar g$ to the predecessor's projection for the new lower label.
In an immediate insertion append $\bar g g$ for the retiring label.
The projected path has twice the level in endpoints. Splicing an
auxiliary pair leaves it unchanged. On a turn about an entrance $z$,
discard the first $2a(\rho(z))+\mathbf 1_{\{z\ {\rm input}\}}$
positions on that arm, reverse the remainder, append it to the
opposite projected path and finally append $z$ if it is an input endpoint. The
predecessor prefix property proves this formula. Form the new paths
before overwriting any old entries. Both arm levels sum to $2i+1$
in round $i$, so the work per new label is $O(r)$.

\paragraph{Finding the last common block.}
Name each discovered nonsingleton block by its unique pending
entrance. Let $B(x)$ be the block name and $P_x=\rho(B(x))$,
using the root itself for both values at a root. While the blocks
differ, replace $y$ by $P_y$ if $P_x\prec P_y$ or
$B(P_x)=B(x)$, and otherwise replace $x$ by $P_x$. Push the old
block name onto the corresponding stack.

Let $c,c'$ be the two exits of the actual last common block,
as in Section~\ref{sec:hi}. The suffixes after them use disjoint
block sets. A jump from a nonempty suffix goes to the label just
before its last block, by the predecessor prefix property. The
parent is outside that block and ranks at least as high as the
corresponding exit, since ranks do not decrease along the
successive predecessor steps away from the root.

To verify the stopping rule, suppose first that $y$ has reached
$c'$ and $x$ has a nonempty suffix. The predecessor of the common
block ranks no higher than either exit, so $P_y\preceq c\preceq P_x$.
Also $B(P_x)\ne B(x)$, forcing the jump on $x$. If $x$ has reached
$c$, then $P_x\preceq c'\preceq P_y$. In case of equality $P_x=c'$
is in the common block. Hence the rule jumps on $y$ in this case
as well as in the strict case. No jump can pass the common block.
The stacks now list precisely the pending entrances that acquire
labels on the two suffixes. No label is revoked, so there are at
most $W$ jumps over the whole search.

\paragraph{Order and unions.}
Only roots, list entries and predecessors of pending names
need order comparisons. Give the roots initial timestamps in the
prescribed order. A new pending name gets its predecessor from a
scanned name on discovery, or from the old predecessor of the
retiring entrance on insertion. The new tip only redirects
predecessors inside the new boundary, where the affected entrances
immediately acquire labels. Thus the new tip itself needs no
timestamp for subsequent comparisons. Conceptually inserting it
immediately after its anchor preserves all comparisons among old
labels. Within the incoming batch, every predecessor equal to the
anchor is replaced by the tip of the same level. This preserves
the preorder of the predecessor keys, ties included.

In \textsc{Join} use the old keys (level, timestamp) to sort
the two stacks of arrivals stably in descending predecessor order,
putting retired names first on a tie. In \textsc{Grow} retain
the prescribed discovery order. Give the arrivals consecutive fresh stamps and append the
nonretired ones to their lists. Mark the high arm and the
involved blocks in two temporary bit arrays, clearing only the
locations just written. Perform the numerical edit below using
the old block names. For each union keep a separate logical name
at the physical representative and move members of the smaller
physical set to the larger, updating their representative pointers.
The size of a member's set at least doubles every time it moves.
The batches have total length at most $W$. Sorting each batch by
stable mergesort and summing the movement bound over the names costs
$O(W\log_2(2W))$ in total. This is where the input width enters.
Since $r\le N=2m$, we have $W\le 12m+2\le 14m$. For every $h$
satisfying \eqref{eq:fit},
\begin{equation}\label{eq:widthcost}
 W\log_2(2W)\le 14m\log_2(32m)\le 14m(6+2h)r.
\end{equation}
Thus the total is $O(Nr(1+h))$ with an absolute constant.
All path copies together take $O(Nr)$ since a name acquires a
label only once.

\subsection{Numerical changes and the history of cuts}

\paragraph{The two entrances.}
For an ordinary insertion the anchor satisfies $c=c'$. The high
suffix is nonempty. If the low suffix were empty we would have
$y=c$, so the inside labeled vertex $x$ would touch $c$. The
predecessor rule of Section~\ref{sec:hi} forces every such inside
neighbor to be unlabeled, a contradiction. Thus the first
entrances $g,g'$ of the two suffixes are distinct, both adjacent
to $c$, both pending, and both on the bud side. They are the only
inside neighbors of $c$. For an immediate insertion take the two
fresh endpoints as $g,g'$. Log their names, the bud $b$, the tip
$t$ and the side of the tip.

\paragraph{Forward numerical edit.}
In~\eqref{eq:hi-insert} the factor restricted to the bud side
is supported on $\{g,g'\}$. On the opposite side its counterpart
is supported on the outside neighbors of $g$. To find those
neighbors, maintain two lists, one per side, beginning with the
roots and original endpoints of that side. Append each new bud
to its list and leave retired names in place. Scan the opposite
list and test adjacency to $g$ and exclusion from the marked
blocks. An earlier tip and all its neighbors are in one old block,
and the boundary takes whole blocks. Thus an earlier tip cannot
be an outside neighbor of $g$. It is also absent from the two
inside entrances. It follows inductively that the old tips keep
all their entries, including zeros at future auxiliary names.

For each neighbor found and for the new tip itself, form all
three entries against $b,g,g'$ in row--column order. Compute the
entire list from the old table, then commit all its entries,
including zeros. This realizes~\eqref{eq:hi-insert} exactly.
To bound the scan lengths, count the unlabeled pool positions on
each side. Both $g$ and $g'$ cease to be free, and at most the
single bud becomes free on the same side. The free count never
increases at any other operation. Thus at most $r$ basic and $N$
nonbasic buds are created. The final lists have lengths at most
$2r$ and $2N$, and scanning opposite lists takes at most
$(2r)N+(2N)r=4Nr$ visits in total.

\paragraph{Storage.}
The search needs indexed access to its edits. To realize this
operation in two available buffers, use a direct address $Wi+j$ for
key $(i,j)$ in the first and a packed log of writes in the second. A write appends the key and value and sets its
address entry to the new log index. At search entry set only the
log length to zero. A read accepts a pointer only if it is in the
current log prefix and the record there has the requested key.
Otherwise it reads the original dictionary with the basis and
singleton masks, returning zero outside its domain. A key with
no writes cannot occur in the prefix, and a written key points
to its last write. This permits arbitrary old buffer contents
without a $W^2$ clearing pass. Each access has bounded cost.

\paragraph{Completed rounds.}
At the end of each completed round $i$ store a page. For every
vertex store the name of its maximal registered cut, leaving the
owner undefined when there is no such cut. In a current blossom
this owner is the bud for all members except the bud itself.
Store also the most recent registration round of each current
blossom. A backwards scan of the identifiers, prepending each
owned vertex to its bucket, gives increasing membership lists
in $O(W)$ work. The page consists of copies of these data, so
later changes to representatives leave it intact.

A short hit in round $k$ has $k$ completed pages. Give every
vertex the same defined owner on a conceptual page $k$ for the
root. Once two vertices have equal defined owners, they continue
to do so because cuts grow by inclusion. Thus the first such
page $i$ gives $D_{H(x,y)}=2i+1$, including the case of a cut
first formed in the unfinished round. For equality in
\eqref{eq:hi-slack} require $f_x+f_y=2i+1$ with $0\le i\le k$,
equal defined owners on page $i$ and, if $i>0$, no equal defined
owners on page $i-1$. The test uses a bounded number of reads.

A proper cut appears on a completed page precisely when its parent
has strictly greater time. Indeed it appears from its registration
round up to but excluding the round of the first strict enlargement.
To emit each shell once, emit the bucket with name $b$ on page
$i<k$ only when its stored registration round is $i$. Name the
shell by $(i,b)$, even when a larger blossom later inherits $b$.
Its members are retrievable by a single bucket lookup and membership
is a single owner test. For any vertex, the freshly emitted owners
observed on successive pages are its chain of shells in increasing
inclusion order. The parent of a shell is the next such owner of
its first member, or $R$ if absent. The first owner of an input
endpoint identifies its direct block. Distinct equal-size shells
are disjoint, so their increasing lists compare by their minima.
Two stable bucket passes on minimum identifier and size suffice
to order the shells. There are $O(W)$ shells. Even scanning all
$k$ pages for each member occurrence to identify the direct pairs
costs $O(W(k+1)^2)=O(Nr)$ in the short regime.

\paragraph{Reverse numerical edit.}
Retain a logged auxiliary pair exactly when its owners differ on
some completed page, treating two undefined owners as equal.
This is equivalent to separation by a shell. For each retained
tip, find the least shell containing it by scanning the pages in
order. This shell separates it from its bud, since some shell
does so. Deliver the tip's name to a bucket at its bud and to
the buckets of all members of that least shell. Every vertex
receives at most $k+1$ names. Apart from its own possible tip,
each name comes from a shell through the vertex. These shells
have pairwise distinct registration rounds and each separates
only one auxiliary pair. Hence all tests and deliveries cost
$O(W(k+1))$.

Process the remaining pairs in reverse insertion order, skipping
the retained pairs. In row--column order let $(u,v)$ be the
current tip and bud, or the bud and tip. For current table $B$
the edit is
\[
       B'_{ij}=B_{ij}-B_{iv}B_{uv}^{-1}B_{uj}.
\]
As before, form the list of changes before any writes. Use
$b,g,g'$ on the bud side. On the other side use the current tip,
the full opposite list and the bucket at $b$. For each name on
that side form the three entries, including all newly created
zeros. This also zeros the pivot row and column.

To justify these lists, the pivot tip still touches only its
bud and the two saved entrances. It had no contact with any
later auxiliary pair, so elimination of those pairs cannot
change its entries. In particular the pivot is still nonzero.
On the opposite list only tips can be missing among the relevant
names. A deleted tip is zero, and an older tip awaiting deletion
cannot meet the current bud by the same order argument. A
retained tip can see outside its least shell only at its own
bud, even after previous deletions, by the cut property in
Section~\ref{sec:hi}. Thus if it touches $b$ it has been
delivered to the bucket at $b$. These lists cover the full
Schur correction. The two opposite lists again cost $O(Nr)$
visits in total and the tip and bucket additions cost
$O(W(k+1))$. This completes the construction of the frozen
matrix and its cut data.

\begin{proposition}\label{prop:phasecost}
Let $h\ge0$ be an integer satisfying \eqref{eq:fit}.
Excluding restoration of the ordinary dictionary, a short phase of
length $\ell=2k+1\ge5$ with $t$ gains costs
\[
 O_{F,\delta}\bigl(Nr(1+h+r^\delta\sqrt{1+t})\bigr).
\]
A long search costs $O(Nr(1+h))$, including a terminating miss.
The constants are independent of $h$.
\end{proposition}
\begin{proof}
For a short miss return the old dictionary. On a hit combine the
search and reverse pass with the shell computation of
Section~\ref{sec:shell} and the sweep of Section~\ref{sec:root}.
For a long hit, mark the input pair identifiers on both projected
paths, toggle each marked pair once and remove the two root
singletons. This takes $O(m+r)$ additional work. Reading and emitting
the dictionary arrays and the control tests fit in $O(Nr)$.

The ordering and merging cost in \eqref{eq:widthcost} is incurred
once per search, even when a short hit leads to several gains.
In the formal accounting \code{UnitSearch.launch\_spec} bounds
the charge of a search by $2250000(h+1)mr$.
Write $C_\delta$ for a positive constant in the rectangular
multiplication bound used by the program. The additional charge
on a short hit in \code{UnitRoot.solveHit\_spec} is at most
\[
  3.1\cdot10^{12}mr+
  \bigl(1.5\cdot10^{10}+40000 C_\delta(4r)^\delta\bigr)
   mr\sqrt{1+t}.
\]
Restoration by Lemma~\ref{lem:restore} concerns $(\ell+1)t$ rows for
the final short-phase endpoint, or $\ell+1$ for a single long gain.
\end{proof}

\section{Optimality and total cost}\label{sec:total}

\subsection{The uncompressed program}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We account for Algorithm~1 on $m$ input pairs with $N=2m$.
We keep $h$ arbitrary subject to \eqref{eq:fit} until the last
step, so all constants below are independent of $h$.

\smallskip
\noindent\emph{Correctness.}
The initial completion is the identity basis.
Proposition~\ref{prop:prefix} exhausts lengths one and three.
If a shorter gain than five still existed, a shortest one would
admit a completion by Lemma~\ref{lem:tightspan}. Thus the first
two sweeps establish $\mathrm{Ready}_2(J)$.
Since $2|J|+|S|=r$, the test $|S|<2$ certifies
$|J|=\lfloor r/2\rfloor$. If $r-|S|<4$, then $|J|\le1$ and the
inequality in Proposition~\ref{prop:prefix} gives $2\nu\le3|J|$.
Integrality implies $\nu=|J|$. These two tests account for both
early exits, including $r=1$.

Suppose a short phase starts with $\mathrm{Ready}_k(J)$, $k\ge2$.
A miss at horizon $k+1$ rules out all lengths below $2k+3$.
On a hit the shortest length must be $\ell=2k+1$, since no
shorter gain is available and each contact has length at most
$2k+1$. Start Algorithm~2 with the empty minor, whose determinant
is one. After $t$ successful extensions, Lemma~\ref{lem:refresh}
gives a completed selection $U$ with $|U|-|J|=t$ and
$d(J,U)=t\ell$. In particular $U$ is tight from the phase start
even if the decoded supports changed during the sweep.
Lemmas~\ref{lem:stack-minors} and~\ref{lem:root-survive} exclude
every extension at the end of the sweep.

By Lemma~\ref{lem:residual}, $\mathrm{Ready}_k(U)$ holds. If there
were a gain of length $\ell$ from $U$, it would be shortest.
Lemma~\ref{lem:tightspan} would complete it using the surviving
singletons, contradicting Lemma~\ref{lem:refresh}. Thus the sweep
also excludes length $\ell$. This argument applied to the empty
minor shows that a hit gives at least one success. Since all lengths
are odd, both branches establish $\mathrm{Ready}_{k+1}$.
Lemma~\ref{lem:restore} gives the corresponding dictionary on a hit.

In the long loop, each success is a shortest gain, so the shortest
length cannot decrease by Lemma~\ref{lem:residual}.
The horizon $\lfloor r/2\rfloor$ suffices because a shortest gain
of length $\ell$ would exchange $\ell+1\le r$ rows. Thus a miss
rules out every gain. At most $\lfloor r/2\rfloor$ successes are
possible even from the empty selection, so the final miss fits the
loop bound. Lemma~\ref{lem:compare} gives optimality. The dictionary
always has one membership bit for each of the $m$ input pairs.
Returning its mask therefore gives a solution on the original
labels of this call, including when columns repeat.

\smallskip
\noindent\emph{Counting gains.}
Let $\mathcal D$ consist of all short lengths visited after the
two initial sweeps, including misses. For $\ell\in\mathcal D$, let
$t_\ell$ be the number of successful extensions of the root minor.
For long lengths $\ell$ let $t_\ell$ be the number of actual gains
of that length. Only the final selection of a short phase is needed
to count its gains. By Lemma~\ref{lem:residual} we may join its
actual endpoints by a chain of exactly $t_\ell$ shortest gains,
all of length $\ell$. These chains are witnesses for the analysis.
They need never be constructed. For example, $t_5=2$ in
Example~\ref{ex:path} requires just one restoration.

Concatenate the chains in phase order and append the actual long
gains. The deficit $u$ decreases by one at every step, so each
positive value occurs at most once before a gain. Applying
\eqref{eq:deficit} at those steps gives
\begin{equation}\label{eq:harm}
 \sum_{\ell\ge5}(\ell+1)t_\ell
 \le r\sum_{u=1}^{\nu}\frac1u\le r(1+\log r).
\end{equation}
The sum is empty if $\nu=0$. By \eqref{eq:cutoff} there are
$O(\sqrt r)$ short phases. At entry to the long loop the shortest
length, if finite, is at least $2k_*+1\ge\sqrt r$. Hence
\eqref{eq:deficit} bounds the remaining number of successes by
$\sqrt r$. This also bounds the number of long searches up to the
single final miss.

\smallskip
\noindent\emph{Summing the charges.}
Each length in $\mathcal D$ occurs in exactly one phase. By
$\sqrt{1+t}\le1+\sqrt t$, Cauchy--Schwarz and \eqref{eq:harm},
\begin{align*}
 \sum_{\ell\in\mathcal D}\sqrt{1+t_\ell}
 &\le |\mathcal D|+
 \left(\sum_{\ell\in\mathcal D}(\ell+1)t_\ell\right)^{1/2}
 \left(\sum_{\ell\in\mathcal D}\frac1{\ell+1}\right)^{1/2}\\
 &=O\bigl(\sqrt r(1+\log r)\bigr).
\end{align*}
This bounds the sum of the $\sqrt{1+t}$ terms in
Proposition~\ref{prop:phasecost}, including misses. The additive
$1+h$ term occurs only $O(\sqrt r)$ times across the two loops.
A short hit restores the dictionary once for $(\ell+1)t_\ell$
rows. Each long success restores it for $\ell+1$ rows. If $a_i$
counts the rows of the $i$th such call, the sum of the multipliers
in Lemma~\ref{lem:restore} is therefore
\[
 \sum_i(1+a_i/\sqrt r)
 \le |\mathcal D|+\sqrt r+
 \frac1{\sqrt r}\sum_{\ell\ge5}(\ell+1)t_\ell
 =O\bigl(\sqrt r(1+\log r)\bigr).
\]

To relate these sums to the program, the two loops pass four arrays
between calls. Each call decodes and emits the dictionary, including
on a terminating search. If $c$ is the charge for a phase on the
packed dictionary, the charge $c'$ including these conversions
satisfies $c'+40\le2c$ by \code{UnitIteration.run\_spec}.
The margin pays for the loop body and tests. Summing over the
visited calls, \code{Phased.exe\_spec} bounds the two loops by
twice the dictionary recurrence plus twenty, with identical output.
Determining the cutoff costs $O(r)$. Combining the initial sweeps,
the two loops and all restorations gives
\begin{align}
 c_{\rm core}
 &\le C_{F,\delta}\bigl(Nr^{3/2+\delta}(1+\log r)
                       +Nr^{3/2}(1+h)\bigr) \notag\\
 &\le K N\bigl(r^{3/2+\varepsilon}+h r\sqrt r\bigr).\label{eq:corebound}
\end{align}
Here $\delta=\varepsilon/2$ and
$1+\log r=O_\varepsilon(r^{\varepsilon/2})$ for $r\ge1$.
The separation in the first line matters. Only one search is
performed per short phase, irrespective of $t_\ell$. Thus the
width term acquires neither the harmonic sum nor the exponent
slack of rectangular multiplication.

Set $m=n$ and $h=\lfloor(\log_2 n)/r\rfloor$ as in
Section~\ref{sec:width}. Since $hr\le\lfloor\log_2 n\rfloor$ and
$N=M$, \eqref{eq:corebound} gives \eqref{eq:any}. Alternatively,
$r\sqrt r\le r^{3/2+\varepsilon}$ gives the factor $1+h$ with
the same $K$. If $n\le 2^{br}$, then $h\le b$.
The only preselected data in Algorithm~1 are the
multiplication scheme and its fixed parameters. Every stopping
decision is made by this one program.
\end{proof}

\subsection{Removing the width factor over finite fields}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Fix the enumeration of $F$ used by Algorithm~3 and let $s=|F|$.
The representative matrix has rank $r$. The replacement and
lifting argument in Section~\ref{sec:width} proves that its optimal
value is the original one and that the lifted mask has length $n$.
By \eqref{eq:size}, the reduced width satisfies \eqref{eq:fit}
with $h=s$, regardless of the original width. Consequently
\eqref{eq:corebound} and the explicit reduction cost give
\[
 c_{\rm finite}\le (128+175s)Mr+K(1+s)Nr^{3/2+\varepsilon}
 \le \bigl(128+175s+K(1+s)\bigr) M r^{3/2+\varepsilon}.
\]
Here $N\le M$ and $r\ge1$. The field enumeration and the tensor are
fixed independently of the input dimensions. This proves
\eqref{eq:finite} for every admissible input.
\end{proof}

\section{Formal statement and reproducibility}\label{sec:lean}

The two statements in the \href{\repo}{companion Lean~4 project}
use the same semantics. For $(z,c)=\mathsf{run}_A(p,())$,
\filelink{UMP/UnitModel.lean\#L298}{Solves}$(p,A,D,\varepsilon)$
means that $z$ has length $n$, its true positions form an optimal
selection, and $c\le D(2n)r^{3/2+\varepsilon}$. Thus the mask and
the charge refer to a single execution. The predicate
$\mathrm{Admissible}(A)$ means $0<r$ and $\operatorname{rank} A=r$.

\paragraph{Arbitrary fields.}
Theorem~\ref{thm:main} is
\filelink{UMP/UnitDeterministic.lean\#L118}{UMP.any\_field\_core}.
Given a field with decidable equality and $\varepsilon>0$, it
establishes \filelink{UMP/UnitWidth.lean\#L58}{AnyFieldSpec} by
choosing $p$ and $K>0$ before the dimensions. For every admissible
input the specification requires
\code{Solves} with $D=K(1+\lfloor(\log_2 n)/r\rfloor)$ and the
separate bound \eqref{eq:any}. For every $b$ the same witnesses
give \code{Solves} with $D=K(1+b)$ on $n\le 2^{br}$.
The specialization \filelink{UMP/UnitDeterministic.lean\#L130}{UMP.real\_core}
uses exact equality on $\mathbb R$.

\paragraph{Fixed finite fields.}
Theorem~\ref{thm:finite} is
\filelink{UMP/UnitDeterministic.lean\#L135}{UMP.deterministic\_unit\_cost}.
The corresponding statement \filelink{UMP/UnitModel.lean\#L304}{UnitCost.Target}
adds a finite enumeration of $F$ and requires \code{Solves}
with a single $D=K_F$ for all $r,n,A$. The two program definitions
in \module{UnitProgram} are
\begin{center}
\begin{minipage}{.94\linewidth}\small
\begin{verbatim}
Complete.core R hq      = Prefix.resume R hq (Complete.more R hq)
Complete.program L R hq = Split.wrap L (Complete.core R hq)
\end{verbatim}
\end{minipage}
\end{center}
Here \code{R} is a fixed coefficient tensor, \code{hq} proves $q\ge2$
and \code{L} enumerates the field. Only the second program needs
\code{L}. No table depending on the input dimensions is supplied.

\paragraph{Correspondence with the proof.}
The arguments above use signed minors and exterior products.
The formal proof works directly with the program, its invariants
and its evaluation rules. The following modules give entry points.
Some local bounds in Section~\ref{sec:early} are sharper than the
budgets used in the formalization.

\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}p{.36\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Argument & Lean modules\\
\midrule
Comparison and tightness & \module{Growth}, \module{HITightFace}, \module{HIStaticShell} \\
Rectangular product & \module{Rect}, \module{RectSeed}, \module{RootSweepPrice} \\
Representatives and input copy & \module{UnitSplitRows}, \module{UnitReindex}, \module{UnitDistinct} \\
Lengths one and three & \module{UnitGreedy}, \module{UnitOneRun}, \module{UnitSecondRun}, \module{UnitPrefixUniform} \\
Search and frozen data & \module{UnitLaunch}, \module{UnitUndoRun}, \module{UnitDeadline} \\
Shell bases and recovery & \module{UnitServe}, \module{UnitPanelSchedule}, \module{UnitPostCost}\\
Root and restoration & \module{UnitRootHit}, \module{UnitRestoreExchange}\\
Summation and loops & \module{UnitLaterSum}, \module{UnitLaterBound}, \module{UnitStepLoops}\\
Width and arithmetic bounds & \module{UnitLaterUniform}, \module{UnitWidth}\\
The two programs & \module{UnitProgram}, \module{UnitDeterministic}\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{The width term.}
In \filelink{UMP/UnitLaterBound.lean\#L45}{UnitLater.width\_bound}
the short rounds contribute at most $\lfloor\sqrt r\rfloor$
width charges and the long loop at most $\lfloor\sqrt r\rfloor+1$.
Relative to the budget for $h=0$, the additional charge is at most
$2\,250\,000\,hmr$ per short round and $2\,300\,000\,hmr$ per long
search, including the final miss. Since $\sqrt r+1\le2\sqrt r$,
the sum is at most $7\,000\,000\,hmr\sqrt r$ before converting
the dictionary recurrence to the program charge.
The uniform estimate
\filelink{UMP/UnitProgram.lean\#L38}{Complete.core\_uniform}
then gives \eqref{eq:corebound} simultaneously for every $h$
satisfying \eqref{eq:fit}. Finally
\filelink{UMP/UnitWidth.lean\#L41}{widthIndex\_factor} uses
$hr\le\lfloor\log_2 n\rfloor$ for the uncompressed input.

\paragraph{The exact charge.}
The stronger results
\filelink{UMP/UnitDeterministic.lean\#L64}{Complete.core\_certified}
and \filelink{UMP/UnitDeterministic.lean\#L98}{Complete.certified}
also give itemized accounts, \code{Receipt.process} and
\code{Receipt.bill}, respectively. Collapsing each account reproduces
the output and the exact charge of its program. Splitting the list
by any predicate on the kinds of entries partitions this total.

The \filelink{UMP/UnitSparse.lean}{numerical table} used in the
search has a separate realization with two reusable buffers.
In the original dimensions put $W_0=2n+r+2(2n+r+1)$.
Use $h=\lfloor(\log_2 n)/r\rfloor$ for Algorithm~1 on the original
input and $h=|F|$ for Algorithm~3. An address array of length at
least $W_0^2$ and a record array of length at least
$(2\,250\,000(h+1)+600\,000)nr$ suffice. Arbitrary initial contents
give the same output at no higher charge. These
\filelink{UMP/UnitSpaceRound.lean}{capacities} concern only this
realization. The main statements require only the input matrix.
Space for the entire program, bit complexity and correctness of
compilation to machine instructions are outside the statements.

\paragraph{Independent checks.}
Two declarations in the review file,
\filelink{UnitCostReview.lean\#L59}{UnitCostReview.checkCore} and
\filelink{UnitCostReview.lean\#L158}{UnitCostReview.checkAll},
spell out independence, maximum cardinality, the cost inequalities
and the buffer guarantees. The second check also gives a lower
bound. If the directory costs $c_{\rm dir}$ and keeps $m$ pairs, then
$c\ge c_{\rm dir}+3+m(6+35r)+26$. Thus the charge includes copying
the representatives even though the inner program sees only
the reduced matrix.

\paragraph{Reproducibility.}
Links refer to the project
\begin{center}
\url{https://github.com/tomabou/linear_matroid_parity_nr32}
\end{center}
\noindent
The project uses Lean 4.34.1 and pins mathlib to revision\\
\code{d13f23b723b8a846827a245b89c10fc7d3f11612}.

From the project root, run \filelink{scripts/verify.sh}{bash scripts/verify.sh}
with Git, Python and the Lean toolchain manager installed.
The \filelink{VERIFICATION.md}{verification guide} also gives a
Linux archive procedure. The checks build the library, inspect
all 1,686 project modules, run regression tests, verify both
independently restated theorems, replay the kernel checks with
\code{leanchecker -v -{}-fresh UMP} and check the review file.
Both main theorems report the axiom dependencies \code{propext},
\code{Classical.choice} and \code{Quot.sound}.
The SHA-256 digest of \filelink{PROOF-SHA256SUMS}{PROOF-SHA256SUMS}
identifies the proof inputs independently of later revisions.
\begin{center}
\footnotesize\texttt{6fda4985399d9d887ea58df4b109d94c18dee051d7b639e0d4cddc7d64e1889b}
\end{center}

\section{Further directions}
Can one remove the additive width term over an arbitrary field?
For the present method it would suffice to implement the ordering
and union operations of Section~\ref{sec:phasecost} in $O(Nr)$
time per search, uniformly in $N$. Another question is whether
the static representation of a positive cut can be maintained
for a sparse graphic input without materializing the dense
fundamental matrix. For practical implementations the choice of
panel widths and multiplication formulas at moderate ranks remains
to be studied.

\paragraph{AI assistance.}
AI tools assisted with the mathematical arguments, the Lean
formalization, the drafting and revision of the manuscript, and
consistency checks. The Lean proof verifies the formal statements.
The mathematical exposition remains subject to independent review.

\clearpage

\begingroup
\linespread{1.045}\small
\phantomsection\pdfbookmark[1]{References}{refs}

\endgroup
\end{document}